\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=24mm,vmargin=22mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={The Monster by Moments: Orders and simplicity from the Griess algebra},pdfauthor={Gerald H\"ohn and Martin Seysen},pdfsubject={Invariant polynomials, trace identities, orders and simplicity from the Griess algebra}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\A}{\mathcal A}
\newcommand{\X}{\mathcal X}
\newcommand{\Tens}{\mathcal S}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\B}{\mathcal B}
\newcommand{\I}{\mathcal I}
\newcommand{\Lb}{\mathcal L}
\newcommand{\R}{\mathbb R}
\newcommand{\Baby}{\mathbb B}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Co}{Co}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\pr}{pr}
\newcommand{\E}{\mathbb E}
\title{The Monster by Moments\\[.35em]\large Orders and simplicity from the Griess algebra}
\author{Gerald H\"ohn \and Martin Seysen}
\date{19 December 2026}

\begin{document}
\maketitle
\begin{abstract}
We determine the orders of the Monster and the Baby Monster from
the distribution of inner products between axes in Conway's model
of the real Griess algebra. The first two moments show that
the Monster acts transitively on axes and on ordered pairs of
orthogonal axes.
We obtain the order of the Baby Monster by counting $2A$ neighbours
of a fixed axis and using the geometry of the Leech lattice.
The third moment over all axes then yields the order of the Monster.

Let $P$ be the $196883$-dimensional orthogonal complement of the
identity in the Griess algebra. Using triality, we show that every
Monster-invariant polynomial on $P$ of degree at most five is
determined by its restriction to the $299$-dimensional trace-free
symmetric square of the Leech lattice representation. The spaces
of homogeneous invariants on $P$ in degrees three, four and five
have dimensions $1$, $2$ and $2$, respectively. Restriction is
injective even on invariant four-linear forms. We deduce Norton's
trace identities and the fusion law of an axis.

The counting argument also provides a new proof that the Monster
is the full automorphism group of the real Griess algebra.
A common argument using extraspecial groups establishes the
simplicity of the Monster and the Baby Monster. The proofs use
neither vertex operator algebras nor the Monster character table.
\end{abstract}

\section{Introduction and main results}

Fischer and Griess independently predicted the Monster in 1973.
Its order was conjectured before its construction
(\cite{GriessHistory}, Sections~14 and~27.1). After Leon and Sims
constructed the Baby Monster \cite{LeonSims}, Griess realized the
Monster as a group of automorphisms of a $196884$-dimensional
commutative nonassociative algebra \cite{Griess}. Tits proved that
the Monster is the full automorphism group of this algebra
\cite{Tits84,Tits}.

The first published proof of the order of the Monster, by Griess,
Meierfrankenfeld and Segev (\cite{GMS}, Corollary~3.7.3), enumerates
the nine double cosets of $2.\Baby$ and uses the orders and structure
of the Baby Monster and several other sporadic groups.
In \cite{HS} we counted axes and ordered orthogonal pairs in
Conway's model of the Griess algebra \cite{Conway} by enumerating
orbits with \texttt{mmgroup} \cite{SeysenFast}. Our proof of
Tits' theorem (\cite{HS}, Theorem~5.7) also used Carnahan's
bounds \cite{Carnahan} and Borcherds' moonshine theorem
\cite{Borcherds}.

Here we obtain both counts from moments of inner products.
Let $N$ count all axes and $b$ those orthogonal to a fixed axis $e$.
Once we prove transitivity on axes and on ordered orthogonal
pairs, the stabilizer of one such pair gives
\[
 |\mathbb M|=N b\,2^{24}|\Co_2|,\qquad
 |\Baby|=b\,2^{23}|\Co_2|,
\]
where $\mathbb M$ and $\Baby$ denote the Monster and the Baby Monster.

To prove transitivity, let $f$ run through any orbit of the full
automorphism group on axes and put $X=1024(e,f)$. The first two
moments give a negative average for $(X-5)(X-8)$. Only $X=6$
can contribute a negative term. Thus every orbit contains a $5A$
neighbour of $e$ and hence $e$ itself, since the two axes of a
$5A$ pair are conjugate under the group generated by their Miyamoto
involutions. The same argument applies to the stabilizer of $e$
on the axes orthogonal to $e$.

To find $b$ we count paths of length two in the graph of $2A$
pairs. A Leech lattice calculation gives $9200$ common neighbours
for an orthogonal pair and $550$ for a $4A$ pair. At the middle
axis, the $2A$ subalgebras pair off the neighbours. Three moments
of the sums and differences within each pair give a second count. Comparing the
counts determines $b$ and several other valencies.

The four remaining types give only three values of $X$. Choose
a cubic that vanishes at these values. The known valencies give
its sum over all axes, and the first three moments of $X$ give
its mean. Dividing the sum by the mean gives $N$.

To compute the third moment we use the fact that, up to scale,
the Griess product defines the only Monster-invariant cubic on the
orthogonal complement of the identity. This follows from
Theorem~\ref{thm:restriction}. Let $V$ be the real span of the
Leech lattice. In degrees at most five the Monster invariants on
this complement restrict bijectively to the $O(V)$-invariants
on the trace-free symmetric square $299_x$, where $O(V)$ acts by
conjugation. The proof compares the action of triality on two
coordinate pairs with one position in common. The theorem also
reduces Norton's trace identities to a matrix calculation.
These identities imply the fusion law needed for the algebraic
Norton--Sakuma theorem \cite{Sakuma,HRS}.

We carry out the count both for the full automorphism group of the
real Griess algebra and for the subgroup generated by
$2^{1+24}_+.\Co_1$ and triality in Conway's construction.
In each case we count only axes whose Miyamoto involutions
\cite{Miyamoto} lie in the group in question. The orders agree,
so the groups coincide. Our simplicity proofs adapt the local
argument of Carnahan \cite{Carnahan} and of our earlier paper \cite{HS}.

\paragraph{Results.}
Let $\B$ be the real Griess algebra in Conway's model, with the
product of \cite{HS}, Section~2.1, and twice the bilinear form used there.
For an elementary axis $v=\operatorname{ax}(x_r)$
(\cite{HS}, Definition~2.3), our conventions are
\[
 e=v/8,\qquad \omega=2\,1_{\B},\qquad
 e^2=2e,\quad(e,e)=\tfrac14,\quad(\omega,\omega)=12.
\]
The form is positive definite and associating, and $1_\B$ is
the identity. In Conway's construction \cite{Conway,Seysen}, let
$H$ denote the subgroup of shape $2^{1+24}_+.\Co_1$ and $t$ the
triality automorphism. We write
\[
 G=\langle H,t\rangle\le K=\Aut_{\R\text{-alg}}(\B).
\]
The set of \emph{axes} is
\[
 \mathcal E=\{e\in\B:e^2=2e,\ (e,e)=1/4\}.
\]
To each axis $e$ we associate a Miyamoto involution $\tau_e\in K$
(Corollary~\ref{cor:small-idempotent-miyamoto}).

\begin{theorem}[Monster]\label{thm:order}
The group $G$ equals $K$. It is nonabelian and simple, and its order is
\[
 2^{46}3^{20}5^9 7^6 11^2 13^3
 \cdot17\cdot19\cdot23\cdot29\cdot31\cdot41\cdot47\cdot59\cdot71.
\]
The axes form a single $K$-orbit of size $97239461142009186000$.
\end{theorem}

\begin{theorem}[Baby Monster]\label{thm:baby}
The stabilizer $K_e$ of each axis $e$ equals $C_K(\tau_e)$.
The quotient $\Baby_e=K_e/\langle\tau_e\rangle$ is nonabelian and simple, of order
\[
 2^{41}3^{13}5^6 7^2
 \cdot11\cdot13\cdot17\cdot19\cdot23\cdot31\cdot47.
\]
The isomorphism type of $\Baby_e$ is independent of $e$.
\end{theorem}

We call $K$ the Monster and $\Baby_e$ the Baby Monster.
We will add a formalization of both theorems to the GitHub repository
for our \emph{ATLAS of finite simple groups in Lean}~\cite{AtlasLean}.

\paragraph{Background.}
We use Conway's multiplication and associating form, the action of
$H$ and $t$ by isometric automorphisms, the elementary axes and the
centralizer theorem
\begin{equation}\label{eq:centralizer}
 C_K(z_0)=H
\end{equation}
for the central involution $z_0$ of $H$
(\cite{Conway}, Section~13, and \cite{HS}, Theorem~2.9).
We also use standard facts about the Leech lattice and the Conway
groups $\Co_1$ and $\Co_2$, including their simplicity \cite{CS},
and the algebraic Norton--Sakuma theorem (\cite{HRS}, Theorems~1.2 and~8.7).

\section{Restriction of invariants and the Norton traces}\label{sec:direct-traces}

Write $L_x(y)=xy$ and $h(x)=(\omega,x)$. At this stage we know
that $G$ preserves the form. The trace identities will imply that
every algebra automorphism does so (Lemma~\ref{lem:finite}).

\paragraph{Conway's three summands.}
Put $Q=O_2(H)\simeq 2^{1+24}_+$ and let $\Lambda$ be the Leech
lattice, of minimum squared length four. In Conway's notation
(\cite{Conway} and \cite{HS}, Section~2.1), the algebra $\B$
decomposes orthogonally under $H$ as
\[
 \B=\underbrace{\A}_{300_x}\ \oplus\
     \underbrace{\X}_{98280_x}\ \oplus\
     \underbrace{\Tens}_{98304_x},
 \qquad 98304_x=4096_x\otimes 24_x .
\]
Write $V=24_x=\Lambda\otimes_{\mathbb Z}\R\simeq\R^{24}$ and
$\Co_0=\Aut(\Lambda)$. The action of $\Co_0$ on $V$ induces an
action of $\Co_1=\Co_0/\{\pm1\}$ on $S^2V$.
\begin{itemize}
\item Identify $\A=S^2V$ with the real symmetric $24\times24$
matrices. Here $H$ acts through $H/Q\simeq\Co_1$. The class of
$g\in\Co_0$ acts by $A\mapsto gAg^T$.
\item The monomial summand $\X$ has a basis $X_\mu$ indexed by
the minimal lines $\{\pm\mu\}$ of $\Lambda$. The group $H$ permutes
these vectors up to sign. On the line $\R X_\mu$ the group $Q$
acts by the character $\chi_\mu$ with label
$\bar\mu\in\Lambda/2\Lambda$. Explicitly,
$\chi_\mu(q)=(-1)^{(\mu,y)}$ if $q$ lifts the class of $y$ in
$Q/\langle z_0\rangle\simeq\Lambda/2\Lambda$.
\item In the tensor product $\Tens=4096_x\otimes 24_x$, the
first factor is the faithful irreducible real $Q$-module of
dimension $4096$. The group $Q$ acts trivially on the second factor.
\end{itemize}
The eigenspaces of the central involution $z_0$ of $H$ are
$\B^+=\A\oplus\X$ and $\B^-=\Tens$. Its conjugates
$z_i=t^iz_0t^{-i}$ satisfy $z_0z_1z_2=1$
(\cite{Seysen}, Theorem~5.1).

For $y\in V$ write $D_y=yy^T$. On $\A$ the product and form are
$A\cdot B=2(AB+BA)$ and $(A,B)=2\tr(AB)$, where juxtaposition
inside the matrix formulas denotes ordinary matrix multiplication.
The identity $1_\B$ is $I_{24}/4$. In particular $h(A)=\tr A$. Put
\[
 P=\omega^\perp,\qquad \A_0=\A\cap P=S^2_0 V=299_x .
\]
The group $G$ preserves $P$, and $H$ acts on $\A_0$ through $\Co_1$.

\subsection{The restriction theorem}

For $x\in\B$ and $A\in\A$ write
\[
 q=(x,x),\quad r=(x^2,x),\quad c_4=(x^2,x^2),\quad
 c_5=(x^2,x^3),\qquad x^3=x(x^2),\qquad p_j=\tr(A^j).
\]
The powers in $p_j$ are ordinary matrix powers.
Write $\R[U]_d$ for the homogeneous polynomials of degree $d$ on $U$.

\begin{theorem}[Restriction to symmetric matrices]\label{thm:restriction}
For $0\le d\le5$ restriction gives
\begin{equation}\label{eq:restriction}
 \R[P]_d^G\ \xrightarrow[\ \sim\ ]{\ \mathrm{res}\ }\ \R[\A_0]_d^{\Co_1}
     =\R[\A_0]_d^{O(V)} .
\end{equation}
The invariant spaces in degrees two through five have the following bases.
\[
\begin{array}{c|c|l|l}
 d&\dim&\text{basis on }P&\text{restriction to }\A_0\\ \hline
 2&1&q&2p_2\\
 3&1&r&8p_3\\
 4&2&c_4,\ q^2&32p_4,\ 4p_2^2\\
 5&2&c_5,\ qr&128p_5,\ 16p_2p_3
\end{array}
\]
The same isomorphism holds for $\B$ and $\A$ through degree five,
with one additional generator $h$, which restricts to $p_1$.
In degrees at most four restriction is injective on $G$-invariant
multilinear forms, both from $P$ to $\A_0$ and from $\B$ to $\A$,
without any symmetry assumption.
\end{theorem}

Two lemmas reduce injectivity to a calculation with two equal
arguments outside $\A$ and at most three matrices in $\A$.

\begin{lemma}[Reduction by crosses]\label{lem:two}
Fix a minimal vector $\beta$. A $G$-invariant multilinear form of
degree at most five on $\B$ is zero if it vanishes on tuples of
matrices in $\A$ and also on such tuples with any two arguments
replaced by $X_\beta$.
\end{lemma}

\begin{lemma}[Orthogonal invariants]\label{lem:orth}
For a minimal vector $\beta$ put $u=\beta/2$ and $W=u^\perp\subset V$.
\begin{enumerate}
\item Every $\Co_0$-invariant polynomial of degree at most five
on $\A$ is $O(V)$-invariant.
\item Every polynomial on $\A$ of degree at most three invariant
under $(\Co_0)_\beta\simeq\Co_2$ is invariant under $O(W)$, acting
on $V=\R u\oplus W$ and fixing $u$.
This also holds for bilinear forms on $\A$.
\end{enumerate}
\end{lemma}

Appendix~\ref{app:crosses} proves Lemma~\ref{lem:two}.
Lemma~\ref{lem:orth}(1) is the Leech lattice case of the
Grassmannian design criterion of Bachoc--Coulangeon--Nebe
(\cite{BCN}, Corollary~4.7 and the examples on p.~13).
The spherical $11$-design property of the minimal vectors concerns
polynomials on $V$. Here the variable is a symmetric matrix.
For instance, $p_4$ and $p_2^2$ agree on every $vv^T$ but are
independent on $\A$.

For $S^2W$, Bachoc (\cite{Bachoc}, pp.~32--33) reports that a
direct computation gives $t=3$ for $\Aut(O_{23})=2\times\Co_2$
in the sense of her Theorem~4.1. Part~(2) also involves the mixed
terms in $S^2(\R u\oplus W)$. We prove both parts directly from
the Golay code in Appendix~\ref{app:tensors}.

Both lemmas remain valid for $P$ and $\A_0$. Indeed, the orthogonal
projection of $\B$ onto $P$ commutes with $G$, maps $\A$ onto
$\A_0$ and fixes every $X_\beta$.

\subsection{Proof of the restriction theorem}

\paragraph{Injectivity.}
Let $\Phi$ be a $G$-invariant $d$-linear form on $P$ vanishing on
$\A_0^d$. In degree five we also assume symmetry, which suffices
by polarization. Lemma~\ref{lem:two} settles the case $d<2$.
For $2\le d\le5$ choose any two positions and write them first.
With $k=d-2$ it remains to show that
\[
 B_\beta(A_1,\ldots,A_k)=\Phi(X_\beta,X_\beta,A_1,\ldots,A_k)
\]
vanishes for $A_i\in\A_0$. The stabilizer in $H$ of the line
$\{\pm\beta\}$ induces $\Co_2$ on $\A_0$ and acts by a sign on
$X_\beta$. The sign occurs twice, so $B_\beta$ is $\Co_2$-invariant.

In the standard coordinate basis $\varepsilon_i$ of $V$ write
\[
 (ii)_1=D_{\varepsilon_i},\qquad
 E_{ij}=(ij)_1=\varepsilon_i\varepsilon_j^T+
                 \varepsilon_j\varepsilon_i^T \quad(i\ne j).
\]
Write $X_{ij},X_{ij}^+$ for the vectors of $\X$ belonging to
$\sqrt2(\varepsilon_i-\varepsilon_j),\sqrt2(\varepsilon_i+\varepsilon_j)$,
respectively, with signs as in \cite{Seysen}, Section~8.1.
Triality fixes diagonal matrices and cycles
\begin{equation}\label{eq:cycle}
 E_{ij}\ \longmapsto\ E'_{ij}=X_{ij}-X_{ij}^+
 \ \longmapsto\ E''_{ij}=X_{ij}+X_{ij}^+
 \ \longmapsto\ E_{ij}.
\end{equation}
We first evaluate $B_\beta$ on diagonal matrices. With $E_{ij}$
in the two chosen positions and trace-free diagonal matrices
elsewhere, $\Phi$ vanishes by hypothesis. Apply $t$ and expand
$E'_{ij}$ in both positions. The mixed terms vanish because the
two lines have distinct $Q$-characters. A Golay sign change on
an octad through $i$ but not $j$ interchanges the lines and fixes
all diagonal matrices, so the remaining terms are equal.
It follows that
\[
 B_{\sqrt2(\varepsilon_i\pm\varepsilon_j)}(D_1,\ldots,D_k)=0
 \qquad(D_i\text{ trace-free diagonal}).
\]

\paragraph{The remaining cubic.}
Since $\Co_0$ is transitive on minimal vectors, we may take
$\beta=\sqrt2(\varepsilon_1-\varepsilon_2)$.
Write $u=\beta/2$ and $W=u^\perp$. Relative to $\R u\oplus W$ put
\[
 A=\begin{pmatrix}a&b^T\\ b&C\end{pmatrix}\in\A_0,\qquad
 a=-\tr C,\qquad f_\beta(A)=B_\beta(A,\ldots,A).
\]
Polarization recovers $B_\beta$ from $f_\beta$. For $k=2$ this
requires symmetry. By Proposition~\ref{pairing}, every
$\Co_2$-invariant bilinear form on $\A_0$ is a combination of
$a_1a_2$, $b_1^Tb_2$ and $\tr(C_1C_2)$, and these are symmetric.

By Lemma~\ref{lem:orth}(2) we can diagonalize $C$ by $O(W)$.
Write its diagonal entries as $\lambda_1,\ldots,\lambda_{23}$.
Independent sign changes of the coordinates of $b$ and the bound
$k\le3$ give
\[
 f_\beta(A)=g(\lambda)+\sum_{i=1}^{23} b_i^2 h_i(\lambda),
 \qquad \deg g\le3,\quad \deg h_i\le1 .
\]
Take $(\varepsilon_1+\varepsilon_2)/\sqrt2$ as the first basis
vector of $W$, followed by $\varepsilon_3,\ldots,\varepsilon_{24}$.
If $\lambda_1=a$ and only $b_1$ is allowed to be nonzero, $A$
is diagonal in the original coordinates, with first entries
$a+b_1,a-b_1$. Hence $f_\beta(A)=0$ for every $b_1$.
Permuting the coordinates of $W$, we see that $g$ and $h_i$
vanish on $\lambda_i=a$ for each $i$. Since $a=-\sum_j\lambda_j$,
the $23$ linear forms $\lambda_i-a$ in $\lambda$ are pairwise
nonproportional. All divide $g$, so
$g=0$. Each $h_i$ is a multiple of $\lambda_i-a$, with the same
constant by permutation symmetry. Thus only $k=3$ remains, with
\[
 f_\beta(A)=c\,b^T(C-aI)b=c\,u^T(A-aI)^3u .
\]

\paragraph{Two overlapping coordinate pairs.}
Put $D=\diag(0,1,-1,0,\ldots,0)$. Applying triality once gives
\begin{equation}\label{eq:overlap}
 \Phi(D,E_{12},E_{12},E''_{13},E''_{13})
   =\Phi(D,E'_{12},E'_{12},E_{13},E_{13}).
\end{equation}
Write $B_{ij}=B_{\sqrt2(\varepsilon_i-\varepsilon_j)}$.
Expanding the two primed arguments on each side as before gives
\[
 B_{13}(D,E_{12},E_{12})=B_{12}(D,E_{13},E_{13}).
\]
Indeed, the mixed terms vanish by $Q$-invariance. The Golay sign
change interchanging the two minimal lines fixes $D$, and any sign
on the repeated matrix occurs twice. By three-transitivity there
is a Mathieu permutation fixing $1$ and interchanging $2,3$.
It negates $D$ and hence takes the left side to the negative of
the right side. Both sides vanish.

For $A=D+vE_{13}$ we have $a=1/2$ and
\[
 (A-aI)u=-\frac{\varepsilon_1+\varepsilon_2}{2\sqrt2}
           +\frac{v\varepsilon_3}{\sqrt2},\qquad
 f_\beta(A)=-\tfrac54cv^2 .
\]
The coefficient of $v^2$ is $3B_{12}(D,E_{13},E_{13})=0$.
Thus $c=0$, proving injectivity by Lemma~\ref{lem:two}.

\paragraph{The image of restriction.}
By Lemma~\ref{lem:orth}, orthogonal diagonalization reduces the
target in \eqref{eq:restriction} to symmetric polynomials in the
eigenvalues with $p_1=0$. Newton's identities give the bases in
the last column of Theorem~\ref{thm:restriction}. Each polynomial
there extends by the indicated Griess product, since $A\cdot A=4A^2$
and $(A,B)=2\tr(AB)$. This proves surjectivity. Finally
$\B=\R1_\B\oplus P$ and $\A=\R1_\B\oplus\A_0$. Expanding in the
fixed direction $1_\B$ gives both assertions for the full spaces.\qed

\subsection{Power traces and the commutator}

We take $\Tr$ on $\B$ unless otherwise indicated. To apply the
restriction theorem we need the action of $L_A$ on the three
summands for $A\in\A$. With $z\in4096_x$ and $v\in24_x$ it is
\[
 \begin{array}{c@{\qquad}r@{\;\longmapsto\;}l}
  \A    & C          & 2(AC+CA),\\[3pt]
  \X    & X_\mu      & (\mu^TA\mu)X_\mu,\\[3pt]
  \Tens & z\otimes v & z\otimes\left(Av+\dfrac{p_1}{8}v\right).
 \end{array}
\]
These formulas follow from \cite{Seysen}, (10.1.3)--(10.1.7),
with our normalization $(X_\mu,X_\mu)=2$ and $(A,C)=2\tr(AC)$.
In particular $I_{24}/4$ acts as the identity on all three summands.

With $h=h(x)$ set
\begin{equation}\label{eq:global-fifth-polynomial}
 P_5(x)=60c_5+80qr+130hc_4+90hq^2
          +140h^2r+100h^3q+14h^5 .
\end{equation}
For a polynomial $f(v)$, we write $[v^i]f(v)$ for the coefficient
of $v^i$ in $f(v)$.

\begin{theorem}[Norton trace identities]
\label{thm:norton-matsuo}\label{prop:global-traces}
For all $s,x,y\in\B$ we have
\begin{align}
 \Tr(L_sL_x^4)&=\tfrac15[v^1]P_5(x+vs),\label{eq:marked-global}\\
 \Tr L_x^5&=P_5(x),\label{eq:global-fifth}\\
 \Tr L_x&=32814h,\label{eq:nt1}\\
 \Tr(L_xL_y)&=4620(x,y)+5084h(x)h(y),\label{eq:nt2}\\
 \Tr L_x^3&=900r+1860hq+744h^3,\label{eq:nt3}\\
 \Tr L_x^4&=216c_4+456hr+156q^2+480h^2q+104h^4,\label{eq:nt4}\\
 \Tr(L_x^2L_y^2)-\Tr(L_xL_yL_xL_y)
 &=282\bigl((x^2,y^2)-(xy,xy)\bigr).\label{eq:nt4diff}
\end{align}
If $e^2=2e$ and $(e,e)=1/4$, then
\begin{equation}\label{eq:nt5diag}
 \bigl(\Tr L_e^j\bigr)_{j=1}^5
 =\left(\frac{16407}{2},\,\frac{5891}{4},\,\frac{4623}{8},
                   \,\frac{9301}{32},\,\frac{86367}{512}\right).
\end{equation}
\end{theorem}
\begin{proof}
\emph{The fifth power.}
Since $L_{gx}=gL_xg^{-1}$ for $g\in G$, Theorem~\ref{thm:restriction}
reduces \eqref{eq:global-fifth} to $A\in\A$. Write $\lambda_i$ for
the eigenvalues of $A$. The first and third summands contribute
\[
 \sum_{i\le j}2^5(\lambda_i+\lambda_j)^5,\qquad
 4096\sum_i(\lambda_i+p_1/8)^5,
\]
respectively. For $1\le k\le5$ the contribution of $\X$ to
$\Tr L_A^k$ is a $\Co_0$-invariant polynomial in $A$, hence
$O(V)$-invariant by Lemma~\ref{lem:orth}(1). We may therefore
average over $O(V)$, replacing each $\mu$ by a uniformly distributed
vector on the sphere of radius two. Equivalently, one may use the
spherical $11$-design property of the normalized minimal vectors
(\cite{DGS}, Example~8.5). For a standard Gaussian vector $g$ in
$V$ the direction is independent of the length and
$\E\|g\|^{2k}=24\cdot26\cdots(24+2k-2)$. Hence
\[
 \sum_{\{\pm\mu\}}(\mu^TA\mu)^k
 =\frac{98280\cdot4^k}{24\cdot26\cdots(24+2k-2)}
       \,\E(g^TAg)^k .
\]
For $k=5$ the factor is $6$. In the expansion
\[
 \E\exp(zg^TAg)=\prod_i(1-2z\lambda_i)^{-1/2}
   =\exp\left(\sum_{j\ge1}\frac{2^{j-1}}{j}p_jz^j\right)
\]
the coefficient of $z^5$ multiplied by $6\cdot5!$ gives the row
for $\X$. The binomial theorem gives the rows for $\A$ and $\Tens$.
\[
\begin{array}{c|rrrrrrr}
 &p_5&p_2p_3&p_1p_4&p_1p_2^2&p_1^2p_3&p_1^3p_2&p_1^5\\ \hline
 \A    &1280&320&160&0&0&0&0\\
 \X    &2304&960&1440&360&480&120&6\\
 \Tens &4096&0&2560&0&640&80&8\\ \hline
 \B    &7680&1280&4160&360&1120&200&14
\end{array}
\]
Since $(h,q,r,c_4,c_5)=(p_1,2p_2,8p_3,32p_4,128p_5)$ on $\A$,
the last row gives \eqref{eq:global-fifth}.

\emph{Differentiation.}
By cyclicity of the trace, differentiating \eqref{eq:global-fifth}
in the direction $s$ gives \eqref{eq:marked-global}. To obtain
the lower traces, take $s=1_\B$. If we put $c_0=3$, $c_1=h/2$,
$c_2=q$ and $c_3=r$, self-adjointness gives
$c_j=(1_\B,L_x^j1_\B)$ for $0\le j\le5$. Differentiation in
this direction sends $c_j$ to $jc_{j-1}$ and $\Tr L_x^j$ to
$j\Tr L_x^{j-1}$ for $j\ge1$. Repeating this operation and
polarizing the quadratic gives \eqref{eq:nt1}--\eqref{eq:nt4}.

\emph{The commutator.}
The two traces on the left of \eqref{eq:nt4diff} agree for $x=y$,
so polarization of a power trace cannot distinguish them.
Instead, polarize \eqref{eq:nt4diff} separately in $x$ and $y$.
By the four-linear assertion of Theorem~\ref{thm:restriction} it
suffices to check the identity for $A,B\in\A$.

Put $J=AB-BA$, the matrix commutator. On $\A,\X,\Tens$ the
commutator $[L_A,L_B]$
acts by $4[J,\,\cdot\,]$, zero and $I_{4096}\otimes J$,
respectively. If $\xi_1,\ldots,\xi_{24}$ are the complex eigenvalues
of $J$, the operator $C\mapsto[J,C]=JC+CJ^T$ on $S^2V$ has
eigenvalues $\xi_i+\xi_j$ for $i\le j$. Since $\tr J=0$,
\[
 \sum_{i\le j}(\xi_i+\xi_j)^2=26\tr(J^2).
\]
By cyclicity the left side of \eqref{eq:nt4diff} is therefore
\[
 -\tfrac12\Tr([L_A,L_B]^2)
 =-\tfrac12(16\cdot26+4096)\tr(J^2).
\]
The expression in parentheses on the right is
$(A,[L_A,L_B]B)=8\tr(A[J,B])=-8\tr(J^2)$, as required.

Finally, if $e^2=2e$ and $(e,e)=1/4$, the associating form gives
$h(e)=q=1/4$, $r=1/2$, $c_4=1$, $c_5=2$, yielding \eqref{eq:nt5diag}.
\end{proof}

\begin{remark}
The quadratic identity \eqref{eq:nt2} is Conway's formula
(\cite{Conway}, p.~528) with the bilinear form doubled and
$\omega=2\,1_{\B}$. In comparing his formulas with Norton's
(\cite{Norton}, Table~2), Matsuo (\cite{Matsuo}, Corollary~4.1
and Note~4.2) takes all five arguments in $P$, where
\eqref{eq:global-fifth} reduces to $\Tr L_x^5=60c_5+80qr$.
Writing $x=x_0+\frac16 h(x)1_{\B}$ with $x_0\in P$ recovers
the general formula from this case and the lower power traces.

More generally, Matsuo (\cite{Matsuo}, Theorem~2.1) derived
trace formulas through degree five for the Griess
algebra of a vertex operator algebra with a sufficiently large
automorphism group. H\"ohn
(\cite{HohnDesigns}, Section~2 and Theorem~3.1) replaced the hypothesis
on the group by a conformal-design condition, and showed that
the homogeneous subspaces of extremal self-dual vertex operator
algebras of central charge $24$ are conformal $11$-designs.
\end{remark}

\section{The spectrum, fusion law and involutions of axes}
\label{sec:small-idempotents-traces}

The commutator identity bounds the spectrum of $L_e$ for an axis
$e$. We then use positivity twice, first for a polynomial in
$L_e$ and then for the squared norms of the blocks of $L_x$.

\begin{lemma}[Norton's inequality]\label{lem:norton-from-four}
For all $x$ and $y$ in $\B$,
\begin{equation}\label{eq:commutator-norton}
 \lVert [L_x,L_y]\rVert_{\mathrm{HS}}^2
 =564\bigl((x^2,y^2)-(xy,xy)\bigr).
\end{equation}
Consequently Norton's inequality $(x^2,y^2)\ge(xy,xy)$ holds, with
equality if and only if $L_x$ and $L_y$ commute.
\end{lemma}
\begin{proof}
By skew-adjointness and cyclicity of the trace, the squared norm
is $-\Tr([L_x,L_y]^2)$, twice the left side of \eqref{eq:nt4diff}.
\end{proof}

\begin{proposition}[Spectrum and fusion law]\label{prop:small-idempotents-axes}
For an axis $e$, write $\B_e(\lambda)$ for the $\lambda$-eigenspace
of $L_e$. Then
\[
 \B=\B_e(2)\perp\B_e(0)
                     \perp\B_e(1/2)\perp\B_e(1/16),
 \qquad \B_e(2)=\R e,
\]
with eigenspace dimensions $1$, $96256$, $4371$ and $96256$, respectively.
In particular $e$ is primitive. The fusion table lists the permitted
eigenvalues, with $\varnothing$ denoting a zero product.
\[
\renewcommand{\arraystretch}{1.25}
\begin{array}{c|cccc}
 &2&0&\tfrac12&\tfrac1{16}\\\hline
2&2&\varnothing&\tfrac12&\tfrac1{16}\\
0&\varnothing&0&\tfrac12&\tfrac1{16}\\
\tfrac12&\tfrac12&\tfrac12&\{2,0\}&\tfrac1{16}\\
\tfrac1{16}&\tfrac1{16}&\tfrac1{16}&\tfrac1{16}&\{2,0,\tfrac12\}
\end{array}
\]
\end{proposition}
\begin{proof}
\emph{Spectrum.}
For an eigenvector $y$ of $L_e$ with eigenvalue $\lambda$,
Lemma~\ref{lem:norton-from-four} gives
\[
 0\le (e^2,y^2)-(ey,ey)
       =\lambda(2-\lambda)(y,y).
\]
Thus $0\le\lambda\le2$. Consider the polynomial
\[
 p(t)=t(t-\tfrac12)^2(t-\tfrac1{16})^2
     =t^5-\frac98t^4+\frac{97}{256}t^3
                       -\frac9{256}t^2+\frac1{1024}t.
\]
The five traces in \eqref{eq:nt5diag} give
\[
 \Tr p(L_e)=\frac{8649}{512}=p(2).
\]
The eigenvector $e$ alone accounts for this trace. Since $p$ is
nonnegative on $[0,2]$, every eigenvalue on $e^\perp$ must be a
root of $p$. This leaves $0$, $1/2$ and $1/16$, and proves that
$\B_e(2)=\R e$. The dimension and the first two traces determine
the remaining multiplicities.

\emph{Products with the zero eigenspace.}
If $x\in\B_e(0)$, then $ex=0$ and $(e^2,x^2)=2(ex,x)=0$.
Thus $[L_e,L_x]=0$ by
\eqref{eq:commutator-norton}. Hence
\begin{equation}\label{eq:zero-fusion}
 \B_e(0)\B_e(\lambda)\subseteq\B_e(\lambda)
 \qquad(\lambda\in\{0,\tfrac12,\tfrac1{16}\}),
\end{equation}
and $\B_e(0)\B_e(2)=0$. For any idempotent in a real commutative
algebra with a nondegenerate Frobenius form, Norton's inequality
alone implies that the $0$- and $1$-eigenspaces are subalgebras
that annihilate one another (\cite{CR26}, Corollary~3.4).
Here the idempotent is $e/2$.

\emph{The remaining fusion entries.}
Write $a=1/2$, $b=1/16$. For a unit vector $x\in\B_e(\lambda)$,
$\lambda\in\{a,b\}$, let $\Pi_\mu$ denote the orthogonal projection
onto $\B_e(\mu)$ and put
\[
 S(\mu,\nu)=\lVert \Pi_\mu L_x\Pi_\nu\rVert_{\mathrm{HS}}^2
             =S(\nu,\mu)\ge0.
\]
The number $S(\mu,\nu)$ vanishes precisely when
$(x\B_e(\mu),\B_e(\nu))=0$. Substituting $L_e=\sum_\mu\mu\Pi_\mu$
and using cyclicity of the trace, we obtain
\begin{equation}\label{eq:weighted-hs}
\begin{aligned}
 \sum_{\mu,\nu} S(\mu,\nu)&=\Tr L_x^2=4620,\\
 \sum_{\mu,\nu}(\mu+\nu)S(\mu,\nu)&=2\Tr L_eL_x^2=1800\lambda+310,\\
 \sum_{\mu,\nu}(\mu+\nu)^2S(\mu,\nu)
 &=2\Tr(L_e^2L_x^2+L_eL_xL_eL_x)\\
 &=764\lambda^2+428\lambda+72.
\end{aligned}
\end{equation}
The first two sums follow from \eqref{eq:nt2} and \eqref{eq:nt3},
since $[v^2]\Tr L_{e+vx}^3=3\Tr L_eL_x^2$. Here $(e,x)=0$ and
$(\omega,x)=0$ since $L_e\omega=2e$. The coefficients of $v^2$
in $q,r,c_4$ are $1,3\lambda,4\lambda+4\lambda^2$, respectively.
For the last sum put $A=\Tr L_e^2L_x^2$ and $B=\Tr L_eL_xL_eL_x$.
The coefficient of $v^2$ in \eqref{eq:nt4} at $e+vx$ is $4A+2B$.
By \eqref{eq:nt4diff}, $A-B=282\lambda(2-\lambda)$. Subtraction gives
\[
 3(A+B)=864\lambda^2+1206\lambda+108-282\lambda(2-\lambda),
\]
which proves the last line of \eqref{eq:weighted-hs}.

Among triples of eigenvalues in $\{a,b\}$ the proposed fusion law
allows only permutations of $(a,b,b)$ to contribute to $(xy,z)$.
Their sum is $a+2b=5/8$. This suggests using
\[
 \phi_\lambda(s)=(s-\lambda)(s+\lambda-\tfrac58).
\]
The first factor removes the terms involving the zero eigenspace
by \eqref{eq:zero-fusion}. The second removes the permitted triples.
Substitution in \eqref{eq:weighted-hs} gives
\[
 \sum_{\mu,\nu}\phi_\lambda(\mu+\nu)S(\mu,\nu)
 =8\lambda^2\phi_\lambda(2+\lambda)
 =\begin{cases}19/2&\lambda=a,\\3/32&\lambda=b.\end{cases}
\]
The right side is exactly the contribution of the two blocks
involving $2$, since $2e$ is a unit vector and $L_x(2e)=2\lambda x$.
Removing them and dividing by $7/256$ leaves
\[
 \begin{array}{ll}
 16S(a,a)+2S(a,b)=0 & (\lambda=a),\\
 15S(a,a)-S(b,b)=0 & (\lambda=b).
 \end{array}
\]
The first line holds for every unit vector $x\in\B_e(a)$.
By nonnegativity it gives $\B_e(a)^2\subseteq\R e\oplus\B_e(0)$.
In the second line $x\in\B_e(b)$, so $(x,\B_e(a)^2)=0$.
By associativity of the form this gives $S(a,a)=0$, hence
$S(b,b)=0$. This excludes the three unwanted triples
$(a,a,a)$, $(a,a,b)$ and $(b,b,b)$, completing the fusion law.
\end{proof}

\begin{corollary}[Miyamoto involutions]\label{cor:small-idempotent-miyamoto}
Every axis $e$ defines an automorphism of $\B$
\[
 \tau_e=I-\frac{8192}{217}L_e(L_e-\tfrac12 I)(L_e-2I),
\]
acting as $-1$ on $\B_e(1/16)$ and $+1$ on the other three
eigenspaces.  Any two axes generate one of the nine
Norton--Sakuma algebras.
\end{corollary}
\begin{proof}
The polynomial in $L_e$ has the stated signs on the four
eigenspaces. Since the fusion law defines a $\mathbb Z/2\mathbb Z$-grading
with odd part $\B_e(1/16)$, this operator preserves multiplication.

For the classification we use the algebraic theorem of
Hall--Rehren--Shpectorov (\cite{HRS}, Theorems~1.2 and~8.7). Over a
field of characteristic zero, a Frobenius axial algebra generated by
two primitive axes of squared norm $1$ with the Monster fusion law for
parameters $1/4$ and $1/32$ is one of the nine Norton--Sakuma algebras.
For each of our axes take $u=e/2$. Then $L_u$ has eigenvalues
$1$, $0$, $1/4$ and $1/32$, and $\langle u,u\rangle=1$ for the
form $\langle\ ,\ \rangle=16(\ ,\ )$. The subalgebra generated by the two
rescaled axes inherits primitivity and the fusion law, since the
spectral projections are polynomials in the multiplication operators.
\end{proof}

\section{Pairs of axes and their involutions}\label{sec:prelim}

We shall pass repeatedly from axes to involutions and back.
Fix an axis $e$. By associativity of the form,
$(e,\omega)=(e,e)=1/4$. Put
\[
 C_e=\B^{\tau_e}=\R e\oplus\B_e(0)\oplus\B_e(1/2),\qquad
 \omega_e=\omega-e,\qquad
 W_e=\B_e(1/2),\qquad
 U_e=\B_e(0)\cap\omega_e^\perp .
\]
Here $\omega_e\in\B_e(0)$ and $\lVert \omega_e\rVert^2=47/4$. When $e$ is
fixed we write $W$ and $U$ for $W_e$ and $U_e$.
On the fixed subalgebra $C_e$ define
\begin{equation}\label{eq:sigma}
 \sigma_e=I+\frac83 L_e(L_e-2I).
\end{equation}
This operator acts as $-1$ on $\B_e(1/2)$ and as $+1$ on
$\R e\oplus\B_e(0)$. By the fusion law it is an algebra
automorphism of $C_e$.

Write $T=\operatorname{type}(e,f)$ for the label $nX$ of the
Norton--Sakuma algebra generated by $e$ and $f$.
By Lemma~\ref{lem:dihedral}, $n$ is the order of $\tau_e\tau_f$
on $\B$. The following table
comes from \cite{HRS}, Lemma~8.3, and \cite{CR}, Table~1 and
Proposition~2.3. In their normalization the inner product of the
two idempotents is $4(e,f)$.
\begin{equation}\label{eq:sakuma}
 \begin{array}{c|rrrrrrrrr}
 T&1A&2A&2B&3A&3C&4A&4B&5A&6A\\ \hline
 1024(e,f)&256&32&0&13&4&8&4&6&5\\
 \operatorname{type}(e,\tau_fe)&1A&1A&1A&3A&3C&2B&2A&5A&3A
 \end{array}.
\end{equation}
Orthogonal axes have type $2B$, and then $ef=0$. For a $2A$ pair
$e,f$ we have $\tau_e f=f$, so $f\in C_e$. By \eqref{eq:sigma}
and the $2A$ multiplication table the third axis of this subalgebra
is $\sigma_e f=e+f-4ef\in\mathcal E$.

\begin{lemma}\label{lem:finite}
The set $\mathcal E$ is finite. Every automorphism of $\B$
preserves the given form.
\end{lemma}
\begin{proof}
An algebra automorphism conjugates multiplication operators.
By \eqref{eq:nt1} and the associating form,
$\Tr L_{xy}=32814(\omega,xy)=65628(x,y)$, which recovers the form.
The table \eqref{eq:sakuma} gives
$(e,f)\le1/32$ for distinct axes, so $\lVert e-f\rVert^2\ge7/16$.
The sphere of radius $1/2$ is compact, so $\mathcal E$ is finite.
\end{proof}

\paragraph{The projected product on $P$.}
For the moment calculations we project both the axes and the
Griess product orthogonally onto $P$. For $x,y\in P$ put
\[
 x*y=\pr_P(xy)=xy-\tfrac13(x,y)1_\B,\qquad \nu_x y=x*y .
\]
In the orthogonal splitting $\R(1_\B/\sqrt3)\oplus P$ we have
\[
 L_x=\begin{pmatrix}0&x^T/\sqrt3\\ x/\sqrt3&\nu_x\end{pmatrix},
 \qquad
 \Tr_P(\nu_x\nu_y)=(4620-\tfrac23)(x,y)
\]
by \eqref{eq:nt2}, where $x^T$ denotes $(x,\,\cdot\,)$.
Thus $*$ determines the form and hence the scalar component of $xy$.
Every automorphism of $(P,*)$ extends uniquely to $\B$ by fixing
$1_\B$. Conversely, every element of $K$ preserves $P$ by
Lemma~\ref{lem:finite}, so $K\simeq\Aut(P,*)$.
Under $e\mapsto x_e=e-\omega/48$ the axes correspond to the solutions
in $P$ of
\[
 (x,x)=\tfrac{47}{192},\qquad x*x=\tfrac{23}{12}x .
\]
This follows by substituting $e=x+1_\B/24$ into the axis equations.
Thus $K_e=K_{x_e}$, and on $P\cap x_e^\perp$ we have
$L_e=\nu_{x_e}+I/24$. In particular $\tau_e$ negates the
$1/48$-eigenspace of $\nu_{x_e}$ and fixes its orthogonal complement
in $P$.

\begin{lemma}[Recovering an axis from its involution]\label{lem:recover}
For every $e\in\mathcal E$ and $x\in\B$,
\begin{equation}\label{eq:recover}
 \Tr(\tau_eL_x)=1070(\omega,x)-16384(e,x).
\end{equation}
In particular $e\mapsto\tau_e$ is injective and equivariant under $K$,
and $\Tr\tau_e=4372$.
\end{lemma}
\begin{proof}
By Corollary~\ref{cor:small-idempotent-miyamoto}, $\tau_e$ is
a cubic polynomial in $L_e$. For $0\le j\le3$ we have
\[
 \Tr(L_e^j L_x)=\frac1{j+1}[v^1]\Tr L_{e+vx}^{j+1}.
\]
By \eqref{eq:nt1}--\eqref{eq:nt4} and $e^2=2e$, every such
coefficient is a linear combination of $(\omega,x)$ and $(e,x)$.
Write $\Tr(\tau_eL_x)=A(\omega,x)+B(e,x)$. Evaluating at
$1_\B$ and $e$ and using the multiplicities gives
\[
 6A+B/8=\Tr\tau_e=4372,\qquad
 (A+B)/4=\Tr(\tau_eL_e)=2+4371/2-96256/16 .
\]
Thus $A=1070$ and $B=-16384$. This determines $(e,x)$ for
every $x$, hence $e$. Equivariance follows from the polynomial
formula for $\tau_e$.
\end{proof}

\section{Irreducible modules from Conway's construction}\label{sec:local}

For the moment calculations we show that $G$ acts irreducibly on
$P$ and that, for one elementary axis $e$, a subgroup of $G_e$
acts irreducibly on both $W_e$ and $U_e$.

\paragraph{Elementary axes.}
Each minimal line $\{\pm\alpha\}$ gives an orthogonal pair of
elementary axes (\cite{HS}, Definition~2.3 and Lemma~2.4)
\begin{equation}\label{eq:elementary}
 e_\alpha^\pm=\tfrac1{16}D_\alpha\pm\tfrac14 X_\alpha .
\end{equation}
Changing the sign of $X_\alpha$ interchanges the superscripts.
For distinct minimal lines,
\begin{equation}\label{eq:elementary-inner}
 (e_\alpha^\epsilon,e_\beta^\delta)
 =\frac{(\alpha,\beta)^2}{128}.
\end{equation}
We next identify the Miyamoto involutions of the elementary axes
(cf.~\cite{HS}, Lemma~2.4). Write $e,g$ for the two axes on
the line of $\alpha$. Since $z_0$ fixes $e$,
equivariance and \eqref{eq:centralizer}
give $\tau_e\in H$. The matrix action of Section~\ref{sec:direct-traces}
shows that $L_e$ acts by zero on $S^2(\alpha^\perp)$ and by $1/2$
on the symmetric products of $\alpha$ with $\alpha^\perp$.
Indeed $\alpha^TA\alpha=0$ on both spaces, so only $D_\alpha/16$
contributes. As $eg=0$, $\tau_e$ also fixes $D_\alpha=8(e+g)$.
Thus $\tau_e$ fixes $\A$ pointwise. The action of $\Co_1$ on
$\A$ is faithful, so $\tau_e\in Q$.

By Lemma~\ref{lem:recover}, $C_Q(\tau_e)$ is the stabilizer of $e$
in $Q$, namely $\ker\chi_\alpha$. The commutator pairing on
$Q/\langle z_0\rangle$ is the nondegenerate Leech pairing modulo
two (\cite{Seysen}, Theorem~6.1). Thus $\tau_e$ has image
$\bar\alpha$, and by injectivity $\tau_g$ is the other lift.
Consequently
\begin{equation}\label{eq:elementary-involutions}
 \tau_{e_\alpha^+}\tau_{e_\alpha^-}=z_0,\qquad
 (\tau_{e_\alpha^\epsilon}\tau_{e_\beta^\delta})^2
 =z_0^{(\alpha,\beta)}.
\end{equation}

\paragraph{A pair adapted to triality.}
Choose $\alpha=\sqrt2(\varepsilon_i-\varepsilon_j)$ and put
\[
 D=(ii)_1+(jj)_1,\qquad a_0=(ij)_1,\qquad
 X=X_{ij},\qquad Y=X_{ij}^+ .
\]
By \eqref{eq:cycle} the elementary pair
\begin{equation}\label{eq:marked-axis}
 e=e_0=\tfrac18(D-a_0-2X),\qquad
 g=g_0=\tfrac18(D-a_0+2X)
\end{equation}
satisfies $te=e$ and $tg=\tfrac18(D+a_0+2Y)$.

\begin{lemma}\label{lem:irreducible}
The $G$-module $P$ is irreducible. For $e=e_0$ the spaces $W_e$
and $U_e$ are irreducible under $J_e=\langle H_e,t\rangle\le G_e$,
where $H_e=C_H(\tau_e)$.
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:restriction} the space of invariant quadratic
forms on $P$ has dimension one. Projection onto a proper nonzero
invariant subspace would yield a second independent quadratic form.

\emph{The fixed spaces of $z_0$.}
Write $W=W_e$ and $U=U_e$. By Lemma~\ref{lem:recover}, $H_e$ is
the stabilizer of $e$ in $H$. It also fixes $g$ and maps onto
the line stabilizer in $\Co_1$, since a lift interchanging $e,g$
can be adjusted by an element of $Q$. Each element of the line
stabilizer has a unique lift to $\Co_0$ fixing $\alpha$. This
identifies the line stabilizer with $(\Co_0)_\alpha\simeq\Co_2$.
We shall obtain the following irreducible $H_e$-constituents.
\[
 \begin{array}{c|l}
 \text{space}&\text{dimensions of constituents}\\ \hline
 W^{z_0}&23,\ 2300\\
 U^{z_0}&1,\ 275,\ 2300,\ 46575
 \end{array}
\]
The calculation preceding \eqref{eq:elementary-involutions} puts
the symmetric products of $\alpha$ with $\alpha^\perp$ in $W$
and $S^2_0(\alpha^\perp)$ in $U$. These spaces of dimensions $23$
and $275$ are irreducible under $\Co_2$. Indeed, by
Lemma~\ref{lem:orth} and its proof, their only invariant quadratic
forms up to scale are the squared norm and $\tr(C^2)$, respectively.
The $H_e$-fixed subspace of $\A\oplus\R X_\alpha$ is spanned by
$e,g,\omega$ and meets $U$ in the line of $g-(\omega-e)/47$.

\emph{The monomial constituents.}
Since $e+g=D_\alpha/8$, the sum $L_e+L_g$ acts on $X_\beta$ by
$(\alpha,\beta)^2/8$. Both operators are positive semidefinite by
Proposition~\ref{prop:small-idempotents-axes}.
For a vector in $W^{z_0}$ or $U^{z_0}$ both $\tau_e$ and
$\tau_g=z_0\tau_e$ act trivially, so we need only lines with
$(\alpha,\beta)$ even. Let $n_i$ count the minimal lines with
$|(\alpha,\beta)|=i$. The Leech minimum leaves only $i=0,1,2,4$,
with $n_4=1$. Applying the Gaussian moment formula of
Section~\ref{sec:direct-traces} to $D_\alpha$ for $k=1,2$ gives
\[
 n_1+4n_2+16=65520,\qquad n_1+16n_2+256=120960.
\]
Thus $n_2=4600$, $n_1=47104$ and $n_0=98280-1-n_1-n_2=46575$.
Both $L_e$ and $L_g$ vanish on the $46575$ lines $\R X_\beta$
with $\beta\perp\alpha$.

Orient the $4600$ lines by choosing $(\alpha,\beta)=2$. To find
their character spaces, restrict the $Q$-characters to
$Q_e=C_Q(\tau_e)$. Since $Q_e/\langle z_0\rangle=\bar\alpha^\perp$,
two distinct characters agree there precisely when their labels
differ by $\bar\alpha$ (\cite{Seysen}, Theorem~6.1). In that case
the three minimal labels sum to zero modulo $2\Lambda$. Some choice
of signs makes the squared length of the sum at most its average
$12$, so the sum is zero by the Leech minimum. Thus all three
pairings have absolute value two. Hence the $46575$ lines have
distinct restricted characters. On the span of the $4600$ remaining
$X_\beta$ with $(\alpha,\beta)=2$, the $Q_e$-character spaces are
the planes spanned by $X_\beta,X_{\alpha-\beta}$.

Each such plane is preserved by $L_e$ and $L_g$, since these commute
with $Q_e$ and preserve $\B^+$. The two operators are conjugate
there by an element of $Q$ interchanging $e,g$, and their sum is
$I/2$. Since $\tau_e$ fixes the plane pointwise and $L_g$ is
positive semidefinite, $L_e$ can have only the eigenvalues $0$
and $1/2$ there. Conjugacy forces its trace to be $1/2$, so
each of the $2300$ planes contributes one line to $W$ and one
to $U$. Within each of the three monomial constituents the
characters on these lines are distinct.

It remains to check transitivity on the character lines. For
$|(\alpha,\beta)|=2$ the proof of Lemma~\ref{lem:cross-span}
makes both minimal lines coordinate pairs whose supports meet in
one position. For $(\alpha,\beta)=0$ the cross containing
$\alpha+\beta$ makes both lines coordinate pairs with the same
support. By transitivity on crosses we may work in the standard
frame. The Mathieu group $M_{24}$ is transitive on each of the
two configurations of supports. We may prescribe the signs on
all the positions involved, since there are at most three and
the dual Golay code has minimum weight eight. The stabilizer
$\Co_2$ of the first line is therefore transitive on the choices
of the second for each value of the absolute inner product.
This proves irreducibility of the three constituents.

\emph{Triality.}
The constituents in each fixed space have distinct dimensions.
In each row of the table below, $t$ maps the vector on the right
from the first constituent to a vector with nonzero projection
onto the second.
\[
\begin{array}{c|l|l}
W&23\longleftrightarrow2300&(ik)_1-(jk)_1\\
U&1\longleftrightarrow46575&g-(\omega-e)/47\\
U&275\longleftrightarrow46575&(kl)_1\\
U&275\longleftrightarrow2300&(ik)_1+(jk)_1
\end{array}.
\]
Here $k,l$ are distinct and outside $\{i,j\}$. In the second row,
$t$ sends $g$ to an axis on the line of
$\sqrt2(\varepsilon_i+\varepsilon_j)$, which is orthogonal to
$\alpha$. The matrices in the last two rows belong to the trace-free
symmetric square of $\alpha^\perp$. By \eqref{eq:cycle} their
images are linear combinations of $X_\mu$ with $|(\alpha,\mu)|$
equal to zero and two, respectively. Since $t$ commutes with $L_e$,
these images lie in the indicated constituents of $U$. The same
argument applies to the first row in $W$. The reverse implications
follow by taking the adjoint $t^*=t^{-1}$.

Now let $S$ be a nonzero $J_e$-invariant subspace of $W$ or $U$.
Its $z_0$-fixed space is nonzero, for otherwise $z_0$ and both its
$t$-conjugates would act on $S$ as $-I$, contrary to $z_0z_1z_2=1$.
As the $H_e$-constituents are pairwise nonisomorphic, $S^{z_0}$
is a sum of some of them. For $v\in S^{z_0}$ the projections
$(1+z_0)t^{\pm1}v/2$ again belong to $S^{z_0}$. The table thus
shows that if $S^{z_0}$ contains one constituent it contains them all.
The orthogonal complement of $S$ in the module under consideration
therefore has no nonzero $z_0$-fixed vector. By the same argument
this complement is zero.
\end{proof}

\begin{corollary}\label{cor:span-finite}
The axes span $\B$, and $K$ is finite.
\end{corollary}
\begin{proof}
The span of the axes contains the nonzero difference
$e_0-g_0\in P$ and hence all of $P$ by irreducibility.
Since $(e_0,\omega)=1/4$, the axes span $\B$. It follows that
$K$ acts faithfully on the finite set $\mathcal E$.
\end{proof}

\begin{lemma}[Dihedral order]\label{lem:dihedral}
For a pair of type $nX$, the operator $\tau_e\tau_f$ on all of $\B$
has order $n$. For odd $n$, the subgroup
$\langle\tau_e,\tau_f\rangle$ contains an element mapping $e$ to $f$.
\end{lemma}
\begin{proof}
The assertion is immediate for equal axes. Otherwise
$D=\langle\tau_e,\tau_f\rangle$ is a finite dihedral group by
Corollary~\ref{cor:span-finite}. Let $m$ be the order of
$\tau_e\tau_f$. The $m$ reflections in $D$ correspond by
equivariance and injectivity to the axes in
$D\{e,f\}=De\cup Df$. In the Norton--Sakuma algebra of type $nX$ this
set has $n$ elements (the extra axes of the $2A$, $4B$ and $6A$
algebras do not belong to it), so $m=n$. For odd $n$ the two
generators are conjugate, which gives the last assertion.
\end{proof}

\section{Transitivity from the first two moments}
\label{sec:transitivity}

Fix $G\le F\le K$. We will compute $|F|$ by counting the axes
$e$ whose Miyamoto involutions belong to $F$. We call such axes
\emph{admissible} for $F$ and put
\[
 \I_F=\{e\in\mathcal E:\tau_e\in F\}.
\]
This finite $F$-set contains the elementary axes, since their
involutions lie in $H$. For admissible $e,f$ the whole dihedral
group $\langle\tau_e,\tau_f\rangle$ lies in $F$. We abbreviate
$\I_F$ to $\I$.

\subsection{A quadratic test for transitivity}

Fix $e=e_0$ and put $\mathcal O_e(F)=\{f\in\I_F:f\perp e\}$.
This set contains $g_0$.

\begin{lemma}[Transitivity]\label{lem:transitive}
The group $F$ is transitive on $\I_F$ and on its ordered orthogonal
pairs. In fact every subgroup $R\le F_e$ containing $J_e$ and all
$\tau_k$ with $k\in\mathcal O_e(F)$ is transitive on $\mathcal O_e(F)$.
\end{lemma}
\begin{proof}
We use the same argument for both actions. In each row of the
table $L$ contains $\tau_k$ for every $k\in Y$ and acts
irreducibly on $U$ by Lemma~\ref{lem:irreducible}.
\[
\begin{array}{c|c|cc|cc}
 Y&L&\Omega&m&U&d'=\dim U\\ \hline
 \I_F&F&\omega&48&P&196883\\
 \mathcal O_e(F)&R&\omega_e&47&U_e&96255
\end{array}
\]
Fix $k\in Y$. It suffices to find a $5A$ neighbour of $k$ in
every $L$-orbit on $Y$. Indeed, by Lemma~\ref{lem:dihedral} the
two axes of a $5A$ pair lie in the same $L$-orbit.

Choose $f$ uniformly from any one orbit. Since
$(\Omega,\Omega)=m/4$ and $(f,\Omega)=1/4$, the vector
$y_f=f-\Omega/m$ belongs to $U$ and has squared length
$\rho_m=(m-1)/(4m)$, namely $47/192$ or $23/94$.
Write $u\otimes v$ for the operator $w\mapsto(v,w)u$.
The mean of $y_f$ is invariant and its second moment is an
invariant self-adjoint operator of trace $\rho_m$. By irreducibility,
\begin{equation}\label{eq:covariance}
 \E y_f=0,\qquad \E(y_f\otimes y_f)=\frac{\rho_m}{d'}I_U .
\end{equation}
Set $X=1024(k,f)=256/m+1024(y_k,y_f)$. Then
$\mu_1=\E X=256/m$ and
$\mu_2=\E X^2=\mu_1^2+1024^2\rho_m^2/d'$. In particular,
\begin{equation}\label{eq:mu12}
 \begin{array}{c|c|c|c}
 m&\mu_1&\mu_2&\E[(X-5)(X-8)]=\mu_2-13\mu_1+40\\ \hline
 48&16/3&361472/12567&-7160/12567\\
 47&256/47&5963776/196695&-96104/196695
 \end{array}
\end{equation}
The last column is negative in both rows. Among the values
in \eqref{eq:sakuma}, only $X=6$ makes $(X-5)(X-8)$ negative.
Thus the chosen orbit contains a $5A$ neighbour of $k$, as required.

Since $\tau_k$ fixes $e$ whenever $k\perp e$, we may take $R=F_e$
in the second row. Transitivity on axes and transitivity of the
stabilizer on orthogonal axes together give the assertion about
ordered pairs.
\end{proof}

\subsection{Leech blocks and the pair stabilizer}

For a $K$-conjugate $z$ of $z_0$ define the \emph{block}
\[
 \Lb(z)=\{e\in\mathcal E:\exists f\in\mathcal E,\ f\perp e,\
                              \tau_e\tau_f=z\}.
\]
We call $e$ and $f$ \emph{opposite} in this block.
By equivariance, $\Lb(xzx^{-1})=x\Lb(z)$ for $x\in K$.

\begin{lemma}[Block closure]\label{lem:block-closed}
The block $\Lb(z_0)$ consists of the $196560$ elementary axes.
Its opposite pairs are the two axes on each minimal line.
If $z$ is $F$-conjugate to $z_0$, all axes of $\Lb(z)$ are admissible.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:transitive} with $F=K$, any ordered orthogonal
pair $e,f$ with $\tau_e\tau_f=z_0$ is the image of $(e_0,g_0)$
under an element of $K$. This element centralizes $z_0$ and hence
lies in $H$ by \eqref{eq:centralizer}. The group $H$ is transitive on
minimal lines and $Q$ interchanges the signs on each line. Thus
the orbit consists precisely of the opposite elementary pairs
\eqref{eq:elementary}. Their involutions lie in $H\le F$ by
\eqref{eq:elementary-involutions}. Conjugation by $F$ gives the
last assertion.
\end{proof}

The stabilizer in $K$ of the ordered pair $(e_0,g_0)$ centralizes
$z_0$ and so lies in $H$. It is therefore $H_e$ for $e=e_0$. Recall from
Lemma~\ref{lem:irreducible} that $H_e$ maps onto $\Co_2$ and
$Q_e=C_Q(\tau_e)$ is the preimage of $\bar\alpha^\perp$. Thus
\begin{equation}\label{eq:baby-local}
 H_e/Q_e\simeq\Co_2,\qquad |Q_e|=2^{24},\qquad
 Z(Q_e)=\langle z_0,\tau_e\rangle .
\end{equation}
The last equality follows because the radical of $\bar\alpha^\perp$
is $\langle\bar\alpha\rangle$. In particular the quotient
\begin{equation}\label{eq:polar-space}
 V_\alpha=Q_e/Z(Q_e)\simeq\bar\alpha^\perp/\langle\bar\alpha\rangle
\end{equation}
is a symplectic space of dimension $22$ over $\mathbb F_2$.
The $46575$ minimal lines orthogonal to $\alpha$ have distinct
images in $V_\alpha$ by the proof of Lemma~\ref{lem:irreducible}.
Since $\Co_2$ permutes these lines transitively and is simple,
its action on $V_\alpha$ is faithful.

\paragraph{Counting ordered orthogonal pairs.}
Let $N=|\I_F|$. By transitivity of $F$ on $\I_F$, the number
$n_T$ of $f\in\I_F$ with $\operatorname{type}(e,f)=T$ is independent
of $e\in\I_F$. We call $n_T$ the \emph{valency} of $T$.
In particular, $b=n_{2B}$ counts the admissible axes orthogonal
to $e$.

Since $H\le F\le K$, the stabilizer of $(e_0,g_0)$ in $F$ is
$H_{e_0}$. Applying orbit--stabilizer twice gives
\begin{equation}\label{eq:order}
 |F|=N\,|F_e|=N\,b\,\frac{|H|}{196560}=N\,b\,2^{24}|\Co_2|,
 \qquad |\Co_2|=42305421312000.
\end{equation}
By Lemma~\ref{lem:transitive}, the product of the involutions of an
orthogonal pair of admissible axes is conjugate to $z_0$ in $F$, so
its trace is $1+299+98280-98304=276$. When working with admissible
axes we consider only blocks $\Lb(z)$ with $z$ conjugate to $z_0$
in $F$. For $e\in\Lb(z)$ the opposite axis $f$ is uniquely
determined by $\tau_f=\tau_e z$ (Lemma~\ref{lem:recover}).
Thus each admissible axis lies in exactly $b$ such blocks.

\subsection{The kernel on the zero eigenspace}
Two elements of $K_e$ that agree on $C_e$ can differ only by
$\tau_e$. We shall use this fact to identify the involution of
the third axis of a $2A$ pair.

\begin{lemma}\label{lem:kernel}
For every axis $e$, the pointwise stabilizer in $K_e$ of
$C_e=\B^{\tau_e}$, or even of $\B_e(0)$, is $\langle\tau_e\rangle$.
\end{lemma}
\begin{proof}
By transitivity of $K$ on $\mathcal E$ we may take $e=e_0$.
The kernel $D$ on $\B_e(0)$ fixes
$g_0$, so $D\le H_e$. But $z_0\notin D$, since its fixed space
in $U_e$ has dimension $1+275+2300+46575=49151<96255$.
As $D$ and $Q_e$ are normal in $H_e$, we have
\[
 [D\cap Q_e,Q_e]\le D\cap\langle z_0\rangle=1,\qquad
 [D,Q_e]\le D\cap Q_e\le Z(Q_e).
\]
Thus $D$ acts trivially on $V_\alpha$. Faithfulness of $H_e/Q_e$
on this space gives $D\le Q_e$, hence
$D\le Z(Q_e)=\langle z_0,\tau_e\rangle$. As $\tau_e\in D$ and
$z_0\notin D$, this gives $D=\langle\tau_e\rangle$. Since $\tau_e$
fixes all of $C_e$, the kernel on $C_e$ is the same group.
\end{proof}

\section{Companion pairs of \texorpdfstring{$2A$}{2A} neighbours}
\label{sec:companions}

The three axes of a $2A$ subalgebra form a \emph{$2A$ triangle}.
We first relate their involutions on the whole algebra.

\begin{proposition}[Companion law]\label{prop:companion}
If $e$ and $f$ in $\mathcal E$ form a $2A$ pair, then $c=e+f-4ef$ belongs to
$\mathcal E$ and $\tau_c=\tau_e\tau_f$ on all of $\B$.
In particular, if $e$ and $f$ belong to $\I_F$, then $c\in\I_F$.
\end{proposition}
\begin{proof}
The $2A$ multiplication table gives $c=\sigma_e f\in\mathcal E$.
Each of the three involutions fixes the three axes. In particular
$\tau_f$ preserves $C_e$ and commutes there with $\sigma_e$ because
it fixes $e$. Conjugating the polynomial for $\tau_f$ inside $C_e$
by the algebra automorphism $\sigma_e$ gives
\[
 \tau_c|_{C_e}=\sigma_e(\tau_f|_{C_e})\sigma_e^{-1}=\tau_f|_{C_e}.
\]
Hence $\tau_c\tau_f\in\langle\tau_e\rangle$ by
Lemma~\ref{lem:kernel}. Since $c\ne f$, injectivity rules out the
identity. This proves $\tau_c=\tau_e\tau_f$ and hence the assertion
about admissibility.
\end{proof}

\begin{lemma}[Commuting involutions]\label{lem:order-two}
Suppose $e,f$ are distinct axes and $\tau_e\tau_f$ has order two.
Then $e,f$ have type $2A$ or $2B$, according as the trace of
$\tau_e\tau_f$ on $\B$ is $4372$ or $276$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:dihedral} leaves only these two types. For type $2A$,
the companion law identifies the product with the involution of the
third axis, of trace $4372$. For type $2B$, the product is conjugate
to $z_0$ by Lemma~\ref{lem:transitive} with $F=K$, and has trace
$276$.
\end{proof}

\begin{lemma}[Common $2A$ neighbours]\label{lem:no-triangle}
No axis is a $2A$ neighbour of all three axes of a $2A$ triangle.
If $u\perp v$, every common $2A$ neighbour of $u$ and $v$ lies in
$\Lb(\tau_u\tau_v)$.
\end{lemma}
\begin{proof}
Suppose $k$ is a $2A$ neighbour of all three vertices $e,f,c$
of a $2A$ triangle. Then $e,f,c$ lie in $C_k$ and the isometric
automorphism $\sigma_k$ maps them to another $2A$ triangle $e',f',c'$.
Since $\tau_k$ commutes with $\tau_e$ and $\tau_f$, the companion
law gives
\[
 \tau_{c'}=\tau_{e'}\tau_{f'}
 =(\tau_k\tau_e)(\tau_k\tau_f)=\tau_e\tau_f=\tau_c .
\]
This contradicts injectivity, since $c'=\sigma_k c$ is the third
axis of the $2A$ pair $k,c$.

Now suppose $u\perp v$ and let $k$ be a common $2A$ neighbour.
Since $uv=0$, the companion $u'=\sigma_k u=k+u-4ku$ satisfies
\[
 (u',v)=(k,v)+(u,v)-4(k,uv)=1/32 .
\]
Thus $u',v$ have type $2A$. For their third axis $l$ we obtain
$\tau_l=\tau_{u'}\tau_v=\tau_k\tau_u\tau_v$. Hence
$\tau_k\tau_l=\tau_u\tau_v$ has trace $276$, so $k\perp l$ by
Lemma~\ref{lem:order-two}. This puts $k$ in the asserted block.
\end{proof}

\begin{lemma}[Common neighbours of a $6A$ pair]\label{lem:6A}
A $6A$ pair $u,w$ has a unique common $2A$ neighbour $c$, with
$\tau_c=(\tau_u\tau_w)^3$. If $u$ and $w$ are admissible, so is $c$.
\end{lemma}
\begin{proof}
Put $D=\langle\tau_u,\tau_w\rangle$ and $q=\tau_u\tau_w$.
By Lemma~\ref{lem:dihedral}, the six axes in
$D\{u,w\}$ form two orbits $Du$ and $Dw$ of size three,
corresponding to the two conjugacy classes of reflections in $D$.
By \cite{CR}, Proposition~2.3(3), the $6A$ algebra contains a
$2A$ triangle $u,u',c$ with $u'\in Dw$, and $c$ is also a $2A$
neighbour of $w$. The distinct reflections $\tau_u,\tau_{u'}$
commute, so their product is the unique involution $q^3$ in
$\langle q\rangle$. The companion law gives $\tau_c=q^3$,
which also proves admissibility when $u,w$ are admissible.

Any other common $2A$ neighbour $k$ is fixed by $D$, so it is
a $2A$ neighbour of every axis in $Du\cup Dw$.
Also $\tau_k$ commutes with $\tau_c=q^3$. By Lemma~\ref{lem:order-two},
$k,c$ have type $2A$ or $2B$. The first case contradicts
Lemma~\ref{lem:no-triangle} applied to $u,u',c$.
In the second case the same lemma puts $u$ and $w$ in
$\Lb(\tau_k\tau_c)$. But no block contains a $6A$ pair,
by \eqref{eq:elementary-inner}.
\end{proof}

Fix an axis $e$. In every $2A$ triangle through $e$, the involution
$\sigma_e$ interchanges the other two axes. Its orbits on the
$2A$ neighbours of $e$ are the \emph{companion pairs}
$\{b_i,d_i\}$, where $d_i=\sigma_e b_i$. Put
\[
 r_i=b_i-d_i,\qquad
 v_i=\frac45(b_i+d_i)-\frac15e.
\]
Since $\sigma_e$ is an isometry of $C_e$ interchanging $b_i,d_i$,
we have
\[
 (r_i,r_j)=2\bigl((b_i,b_j)-(b_i,d_j)\bigr),\qquad
 (v_i,v_j)=\frac{32}{25}\bigl((b_i,b_j)+(b_i,d_j)\bigr)-\frac1{100}.
\]
In particular $\lVert r_i\rVert^2=7/16$ and $\lVert v_i\rVert^2=7/20$. Moreover
$r_i\in W_e$, $v_i\in\B_e(0)$ and $(v_i,\omega_e)=7/20$.

\begin{lemma}[Inner products of companion pairs]\label{lem:paired}
For two distinct companion pairs, the possibilities up to
interchanging $b_j$ and $d_j$ are given below. This interchange
swaps the first two columns and negates the third.
\begin{equation}\label{eq:paired}
\begin{array}{cc|cc}
\operatorname{type}(b_i,b_j)&\operatorname{type}(b_i,d_j)
 &(r_i,r_j)&(v_i,v_j)\\ \hline
2A&2B&1/16&3/100\\
3A&6A&1/64&1/80\\
4A&4A&0&1/100\\
4B&4B&0&0
\end{array}.
\end{equation}
\end{lemma}
\begin{proof}
The companion law gives $\tau_{d_j}=\tau_{b_j}\tau_e$.
As $\tau_e$ fixes $b_i$, we have $\tau_{b_j}b_i=\tau_{d_j}b_i$.
By the last row of \eqref{eq:sakuma}, $\operatorname{type}(b_i,b_j)$
and $\operatorname{type}(b_i,d_j)$ belong to the same one of the sets
\[
 \{2A,2B\},\quad\{3A,6A\},\quad\{3C\},\quad
 \{4A\},\quad\{4B\},\quad\{5A\}.
\]
Type $1A$ does not occur, because the companion pairs are distinct.

Write $q_0=\tau_{b_i}\tau_{b_j}$ and
$q_1=\tau_{b_i}\tau_{d_j}=\tau_e q_0$. The involution $\tau_e$
commutes with $q_0$. If $q_0$ has odd order $n$, then $q_1$ has order
$2n$. This excludes $(3A,3A)$, $(3C,3C)$, and $(5A,5A)$.

The possibility $(2A,2A)$ would make $b_i$ a $2A$ neighbour of every
axis of the triangle with vertices $e$, $b_j$ and $d_j$, contrary to
Lemma~\ref{lem:no-triangle}.
If $b_i\perp b_j$, the calculation in the second part of
Lemma~\ref{lem:no-triangle} with $k=e$ gives $(b_i,d_j)=1/32$.
This excludes $(2B,2B)$.

Finally, if $b_i,b_j$ form a $6A$ pair, then $e$ is a common $2A$
neighbour of this pair, so $\tau_e=q_0^3$ by Lemma~\ref{lem:6A} and
$q_1=q_0^4$ has order $3$. This excludes $(6A,6A)$. Substitution
in the formulas for $(r_i,r_j)$ and $(v_i,v_j)$ gives the last
two columns of \eqref{eq:paired}.
\end{proof}

\section{Counting neighbours and the order of the Baby Monster}
\label{sec:blocks}

We determine $a=n_{2A}$ and $b=n_{2B}$ by counting paths
$u,k,w$ in which both steps have type $2A$. We take the endpoints
to be of type $2B$, $4A$ or $6A$. For fixed endpoints we count
the middle axes in a Leech block or a $6A$ subalgebra. For fixed
$k$ we use the moments of the companion pairs. Until
Section~\ref{sec:baby} we count admissible axes and blocks
indexed by $F$-conjugates of $z_0$, unless stated otherwise.

\subsection{Blocks through pairs of axes}

By conjugating in $F$ we may identify any such block with
$\Lb(z_0)$. Within the block, \eqref{eq:elementary-inner} gives the valencies
\begin{equation}\label{eq:block-valencies}
 9200\quad\text{for type $2A$},\qquad
 94208\quad\text{for type $4A$}.
\end{equation}
Indeed, for a fixed minimal vector there are $4600$ minimal
vectors at inner product $2$ and $47104$ at inner product $1$
by the proof of Lemma~\ref{lem:irreducible}. Each corresponding
line carries two elementary axes.

A $4A$ pair $e,f$ lies in exactly one block, namely $\Lb(z)$
with $z=(\tau_e\tau_f)^2$. Indeed, $e\perp\tau_f e$ and
$f\perp\tau_e f$ by \eqref{eq:sakuma}. All four axes are admissible
and $\tau_e\tau_{\tau_f e}=\tau_f\tau_{\tau_e f}=z$.
Conversely, if $e,f$ lie in $\Lb(z')$, then
$(\tau_e\tau_f)^2=z'$ by \eqref{eq:elementary-involutions}. Counting
incidences between $4A$ neighbours of $e$ and blocks through $e$ gives
\begin{equation}\label{eq:4A}
 n_{4A}=94208\,b.
\end{equation}

\subsection{Counting the middle axes}

\begin{lemma}[Common neighbours of a pair]\label{lem:4A-block}
For admissible axes $u,w$ of type $T\in\{2B,4A,6A\}$, the number
$p_T$ of common $2A$ neighbours in $\mathcal E$ is
\begin{equation}\label{eq:ratio}
 p_{2B}=9200,\qquad p_{4A}=550,\qquad p_{6A}=1.
\end{equation}
All these neighbours are admissible.
\end{lemma}
\begin{proof}
The $6A$ case is Lemma~\ref{lem:6A}. If $u\perp w$, all common
$2A$ neighbours lie in $\Lb(\tau_u\tau_w)$ by
Lemma~\ref{lem:no-triangle}. The two opposite axes have the same
inner products with the axes on every other line. Thus all $9200$
$2A$ neighbours of $u$ in the block are also neighbours of $w$.

For type $4A$ every common $2A$ neighbour is fixed by $\tau_w$,
so it is also a $2A$ neighbour of $\tau_w u$. Applying the
orthogonal case to $u,\tau_w u$ puts it in the unique block
through $u,w$. In both cases the block consists of admissible
axes by Lemma~\ref{lem:block-closed}.

It remains to count the common neighbours of a $4A$ pair inside
its block. Choose labels $\alpha,\beta$ for $u,w$ with
$(\alpha,\beta)=1$. For each of the $4600$ minimal vectors $\gamma$
with $(\alpha,\gamma)=2$, put $t_\gamma=(\beta,\gamma)$.
The involution $\gamma\mapsto\alpha-\gamma$ replaces $t_\gamma$
by $1-t_\gamma$. The Leech minimum bounds both absolute values
by two, so $t_\gamma\in\{-1,0,1,2\}$. By \eqref{eq:elementary-inner}
the two axes on the line of $\gamma$ are common neighbours
precisely when $t_\gamma=2$.

For each of the $4600$ vectors $\gamma$, the projection
$\gamma_\perp=\gamma-\alpha/2$ onto $\alpha^\perp$ has squared
length three. By irreducibility of $\Co_2$ on $\alpha^\perp$
and comparison of traces,
\[
 \sum_\gamma \gamma_\perp \gamma_\perp^T
 =\frac{4600\cdot3}{23}\left(I-\tfrac14\alpha\alpha^T\right).
\]
Since $(\beta,\gamma_\perp)=t_\gamma-1/2$, we obtain
\[
 \sum_\gamma t_\gamma(t_\gamma-1)
 =\sum_\gamma(\beta,\gamma_\perp)^2-\frac{4600}4
 =600\left(4-\tfrac14\right)-1150=1100 .
\]
Only $t_\gamma=-1$ and $t_\gamma=2$ contribute. Each contributes
two, and the involution interchanges the two sets of vectors.
Thus $1100/4=275$ lines have $t_\gamma=2$, giving $550$ common
neighbours.
\end{proof}

\subsection{Three local moments}\label{sec:local-equations}
Fix an axis $e$ and group its $a$ neighbours of type $2A$ into
companion pairs $\{b_i,d_i\}$. Choose one pair $\{b_j,d_j\}$.
For $1\le m\le4$ let $\ell_m$ count the indices $i\ne j$ for which
the two pairs occur in row $m$ of \eqref{eq:paired}.
To determine these counts, we sum $R$, $V$ and $V^2$ over all
$a/2$ indices $i$, including $j$, where
\[
 R=4096(r_i,r_j)^2,\qquad V=400(v_i,v_j),\qquad
 \eta=\frac{49a}{502665}.
\]
The stabilizer $F_e$ permutes the $v_i$ and the pairs $\{\pm r_i\}$.
By Lemma~\ref{lem:irreducible} and transitivity of $F$ on $\I_F$,
$W_e$ and $U_e$ are irreducible $F_e$-modules. Hence
$\sum_i r_i\otimes r_i$ and
$\sum_i(v_i-\bar v)\otimes(v_i-\bar v)$ are scalar on $W_e$ and
$U_e$, respectively. Here the mean $\bar v$ is fixed by $F_e$ in
$\B_e(0)=\R\omega_e\oplus U_e$, so
\[
 \bar v=\frac7{235}\omega_e,\qquad
 \lVert \bar v\rVert^2=\frac{49}{4700},\qquad
 \lVert v_i-\bar v\rVert^2=\frac{399}{1175}.
\]
Taking traces determines the two scalars. The numbered columns
below correspond to the four rows of \eqref{eq:paired}.
\begin{equation}\label{eq:frames}
\renewcommand{\arraystretch}{1.25}
\begin{array}{c|r|rrrr|l}
 &i=j&1&2&3&4&\sum_i\\ \hline
 R   &784&16&1&0&0&392a/4371=920\eta\\
 V   &140&12&5&4&0&98a/47=21390\eta\\
 V^2 &19600&144&25&16&0&4419016a/502665=90184\eta
\end{array}
\end{equation}
Indeed $\sum_i R=4096(a/2)\|r_j\|^4/4371$ and
$\sum_i V=400(a/2)\|\bar v\|^2$. For the last row the cross term
vanishes because $\sum_i(v_i-\bar v)=0$, giving
\[
 \sum_i V^2=400^2\frac a2\left[
 \left(\frac{49}{4700}\right)^2+
 \frac1{96255}\left(\frac{399}{1175}\right)^2\right].
\]

We want two equations involving only $\ell_1$, $\ell_3$ and
$\eta$. The combinations $V^2-4V-5R$ and $V^2-25R$ both vanish
in columns two and four. The first also vanishes in column three,
the second on the diagonal. Summing gives
\begin{equation}\label{eq:row-combinations}
\begin{aligned}
 16(945+\ell_1)&=\sum_i(V^2-4V-5R)=24\eta,\\
 16(\ell_3-16\ell_1)&=\sum_i(V^2-25R)=67184\eta .
\end{aligned}
\end{equation}
It follows that $\ell_1$ and $\ell_3$ depend only on $a$.
The sum of $R$ determines $\ell_2$, and
$\ell_4=a/2-1-\ell_1-\ell_2-\ell_3$. Thus all four counts are
independent of $e$ and $j$.

\begin{lemma}[Counting paths of length two]\label{lem:block-ratio}
The local counts satisfy
\[
 a\ell_1=9200b,\qquad 2a\ell_3=550\cdot94208\,b,\qquad
 a\ell_2=n_{6A}.
\]
In particular $\ell_3=2816\ell_1$.
\end{lemma}
\begin{proof}
Fix $u$ and count paths $u,k,w$ with both steps of type $2A$
and $\operatorname{type}(u,w)=T$. Choosing $w$ first gives $n_Tp_T$
paths. Instead choose one of the $a$ possible middle axes $k$
and fix the companion pair at $k$ containing $u$. For each
other companion pair, \eqref{eq:paired} gives the number of
choices for $w$. Row one gives one endpoint of type $2B$,
row three gives two of type $4A$, and row two gives one of type
$6A$. Equating the counts gives the three identities by
\eqref{eq:4A} and \eqref{eq:ratio}. The first two yield
\[
 \ell_3=\frac{550\cdot94208}{2\cdot9200}\,\ell_1=2816\ell_1 .\qedhere
\]
\end{proof}

Substituting $\ell_3=2816\ell_1$ in \eqref{eq:row-combinations}
and dividing by $16$ gives
\[
 945+\ell_1=\tfrac32\eta,\qquad 2800\ell_1=4199\eta .
\]
Multiplying the first equation by $2800$ and subtracting the
second gives $\eta=2800\cdot945$. Hence
\[
 \ell_1=3968055,\qquad
 \ell_2=920\eta-784-16\ell_1=2370830336,
\]
where the last step uses the sum of $R$ in \eqref{eq:frames}.
Lemma~\ref{lem:block-ratio} now gives
\begin{equation}\label{eq:localvalues}
 \begin{aligned}
 a&=502665\eta/49=27143910000,\\
 b&=a\ell_1/9200=11707448673375,\\
 n_{6A}&=a\ell_2=64353605265653760000.
 \end{aligned}
\end{equation}
All three numbers are independent of $F$.

\begin{lemma}[Blocks through a $2A$ pair]\label{lem:pair-blocks}
Every admissible $2A$ pair $u,k$ lies in exactly $\ell_1$ blocks.
\end{lemma}
\begin{proof}
Fix the companion pair at $k$ containing $u$. Each of the $\ell_1$
pairs in the first row of \eqref{eq:paired} contains exactly one
axis $w$ orthogonal to $u$, and no other pair contains such an axis.
By Lemma~\ref{lem:no-triangle}, $\Lb(\tau_u\tau_w)$ contains $k$.
Conversely, in any block through $u,k$ the axis opposite $u$ is a
$2A$ neighbour of $k$ by \eqref{eq:elementary-inner}. These maps
are inverse.
\end{proof}

\begin{corollary}[Transitivity on companion pairs]\label{cor:pair-orbit}
The group $F_e$ is transitive on the admissible $2A$ neighbours of
$e$ and hence on their companion pairs.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:pair-blocks}, each such neighbour lies in
exactly $\ell_1>0$ blocks through $e$. The blocks through $e$
correspond to the admissible axes orthogonal to $e$, so $F_e$
permutes them transitively by Lemma~\ref{lem:transitive}.
It suffices to work in $\Lb(z_0)$ with $e=e_0$.

Here $H_e$ induces $\Co_2$, transitive on the $4600$ lines with
$|(\alpha,\beta)|=2$ by the proof of Lemma~\ref{lem:irreducible}.
On each line $Q_e$ interchanges the signs, since
$\bar\beta\notin\langle\bar\alpha\rangle$ makes its character
nontrivial on $\bar\alpha^\perp$. This proves the assertion,
as the companion map commutes with $F_e$.
\end{proof}

\subsection{The order of the Baby Monster}\label{sec:baby}
Here we take $F=K$, so every axis is admissible.
\begin{theorem}[Baby Monster order]\label{thm:baby-order}
For every axis $e$ we have $K_e=C_K(\tau_e)$, and
$\Baby_e=K_e/\langle\tau_e\rangle$ acts faithfully on $U_e$.
All these quotients are isomorphic, of order
\begin{align*}
 |\Baby_e|&=4154781481226426191177580544000000\\
 &=2^{41}3^{13}5^6 7^2\cdot11\cdot13\cdot17\cdot19\cdot23\cdot31\cdot47.
\end{align*}
\end{theorem}
\begin{proof}
The centralizer assertion follows from equivariance and injectivity
of $e\mapsto\tau_e$ (Lemma~\ref{lem:recover}). As $K_e$ fixes
$\omega_e$, its kernel on $U_e$ is the kernel on
$\B_e(0)=\R\omega_e\oplus U_e$, namely $\langle\tau_e\rangle$
by Lemma~\ref{lem:kernel}. Transitivity makes all pairs
$(K_e,\tau_e)$ conjugate in $K$, so the quotients are isomorphic.

By \eqref{eq:order} and \eqref{eq:localvalues},
\[
 |K_e|=b\,2^{24}|\Co_2|=8309562962452852382355161088000000 .
\]
Dividing by two gives the stated order of $\Baby_e$.
\end{proof}

\section{The third moment and the order of the Monster}\label{sec:cubic}

Return to an arbitrary $G\le F\le K$ and fix $e\in\I_F$.
Only $n_{3A},n_{3C},n_{4B}$ and $n_{5A}$ remain unknown.
To find $N=|\I_F|$ we eliminate all four using the third
moment of $X=1024(e,f)$ for $f$ uniform on $\I_F$.

Put $x_f=f-\omega/48$, $\rho=\|x_f\|^2=47/192$ and $d=196883$.

\begin{theorem}[Third moment of the centred axes]\label{thm:third-moment}
Choose $f$ uniformly from any nonempty $G$-invariant set of axes,
in particular from $\I_F$ for any $G\le F\le K$. For all $x,y,z\in P$,
\begin{equation}\label{eq:third-tensor}
 \E_f(x,x_f)(y,x_f)(z,x_f)=c\,(xy,z),
 \qquad c=\frac{(23/12)\rho}{(4620-2/3)d}
          =\frac{23}{44583292416}.
\end{equation}
\end{theorem}
\begin{proof}
The left side is a $G$-invariant symmetric trilinear form.
By Theorem~\ref{thm:restriction} the $G$-invariant cubics on $P$
are spanned by $(x^2,x)$. Polarization gives the stated identity
up to a scalar $c$.

To compute $c$, fix a unit vector $x\in P$ and an orthonormal
basis $(u_i)$ of $P$. Substitute $y=u_i$, $z=\nu_xu_i$ and sum
over $i$. Using the trace formula for $\nu_x$ in
Section~\ref{sec:prelim} and the covariance calculation
of \eqref{eq:covariance} for the chosen $G$-invariant set, we obtain
\[
 c(4620-\tfrac23)=c\Tr_P(\nu_x^2)
 =\E_f(x,x_f)(x,x_f*x_f)
 =\tfrac{23}{12}\E_f(x,x_f)^2
 =\tfrac{23}{12}\frac{\rho}{d}.\qedhere
\]
\end{proof}

\paragraph{Counting the axes.}
Now choose $f$ uniformly from $\I_F$.
Putting $x=y=z=x_e$ in \eqref{eq:third-tensor} gives
$\E_f(x_e,x_f)^3=c(23/12)\rho$. Since
$X=1024(x_e,x_f)+16/3$, we obtain from \eqref{eq:covariance}
\begin{equation}\label{eq:mu3}
 \mu_3=\E X^3
 =1024^3c\,\tfrac{23}{12}\rho+
   16\cdot1024^2\frac{\rho^2}{d}+\left(\frac{16}{3}\right)^3
 =\frac{4559044608}{29025581}.
\end{equation}

The values of $X$ for types $3A$, $3C$, $4B$ and $5A$ are
$13$, $4$, $4$ and $6$, respectively. We therefore take
\[
 p(X)=(X-13)(X-4)(X-6)=X^3-23X^2+154X-312.
\]
For the five remaining types $1A$, $2A$, $2B$, $4A$ and $6A$,
table~\eqref{eq:sakuma} gives the values $15309000$, $13832$,
$-312$, $-40$ and $8$ for $p(X)$. Using \eqref{eq:mu12},
\eqref{eq:4A} and \eqref{eq:mu3}, we find
\[
 \frac{1978936}{408811}\,N
   =N\,\E p(X)
   =15309000+13832a-3768632b+8n_{6A} .
\]
Substituting \eqref{eq:localvalues}, we obtain
\begin{equation}\label{eq:N}
 N=97239461142009186000.
\end{equation}
It follows from \eqref{eq:order} that
\[
 |F|
 =808017424794512875886459904961710757005754368000000000,
\]
with the factorization in Theorem~\ref{thm:order}. The order
is independent of $F$. Taking $F=G$ and $F=K$ gives $|G|=|K|$.
Since $G\le K$, we obtain $G=K=\Aut_{\R\text{-alg}}(\B)$.
As $\I_K=\mathcal E$, Lemma~\ref{lem:transitive} gives a single
$K$-orbit of all $N$ axes. This proves the order and orbit
assertions of Theorem~\ref{thm:order}.

\section{Simplicity of the two groups}\label{sec:monster-simplicity}

For the Monster we show that every nontrivial normal subgroup
contains $C_K(z_0)=H$ and the triality element $t$. These generate
$K$ by Section~\ref{sec:cubic}. For the Baby Monster we use the
images of $z_0$ and $t$ in $K_{e_0}/\langle\tau_{e_0}\rangle$
and the transitivity statement of Lemma~\ref{lem:transitive}.
The argument follows \cite{Carnahan}, Theorem~4.12, and
\cite{HS}, Theorem~5.6.

\subsection{A local criterion}

\begin{lemma}\label{lem:local-simple}
Let $z_0$ be an involution of a finite group $X$. Suppose that
$L=C_X(z_0)$ has a normal extraspecial subgroup $E$ of order
$2^{1+2m}$, with $m\ge2$ and centre $\langle z_0\rangle$.
Assume that $L/E$ is nonabelian simple and acts faithfully and
irreducibly on $E/Z(E)$. Suppose further that an element $t\in X$
of order three satisfies $tz_it^{-1}=z_{i+1}$ for $i$ modulo three,
where $z_1\in E\setminus Z(E)$ and $z_2=z_0z_1$.
Then every nontrivial normal subgroup of $X$ contains $\langle L,t\rangle$.
\end{lemma}
\begin{proof}
Let $1\ne D\trianglelefteq X$ and put $A=D\cap L$. If $A=1$,
then $C_D(z_i)=1$ for all three conjugate involutions. Let $s$
be the automorphism of $D$ induced by any one of them. The map
$d\mapsto d^{-1}s(d)$ is injective, hence surjective, and $s$
inverts every element of its image. All three involutions would
therefore act by inversion. Since their product is the identity,
each would act trivially, contrary to $C_D(z_0)=1$. Thus $A$ is
a nontrivial normal subgroup of $L$.

\emph{The extraspecial subgroup.}
If $A\cap E=1$, then $[A,E]=1$, so faithfulness gives $A\le E$,
a contradiction. Thus $A\cap E$ is a nontrivial normal subgroup
of the $2$-group $E$ and meets its centre nontrivially. Hence
$z_0\in D$, and normality gives $z_1\in A\cap E$. Since $z_1$
is noncentral, irreducibility on $E/Z(E)$ now gives $E\le A$.

\emph{The centralizer.}
For the commutator form on $E/Z(E)$ the hyperplane
$C_E(z_2)/Z(E)=(z_2Z(E))^\perp$ has dimension $2m-1>m$,
so it is not totally isotropic. Hence
$C_E(z_2)'=\langle z_0\rangle$. Since $tC_E(z_2)t^{-1}\le D\cap L=A$,
we have $z_1\in A'$. Thus $A\ne E$, as $E'=\langle z_0\rangle$,
and simplicity of $L/E$ gives $A=L$.

\emph{Triality.}
Choose $s\in E$ with $[s,z_1]=z_0$ by nondegeneracy. Conjugation
by $s$ interchanges $z_1,z_2$. Thus $tst$ centralizes $z_0$, since
the three successive conjugations carry $z_0$ to $z_1$, then to
$z_2$ and back to $z_0$. Hence $tst\in L\le D$. Modulo $D$ this
gives $t^2=1$, whence $t\in D$.
\end{proof}

\subsection{The two binary modules}
For the Monster and the Baby Monster the spaces $E/Z(E)$ in
Lemma~\ref{lem:local-simple} will be
$V_2=Q/\langle z_0\rangle\simeq\Lambda/2\Lambda$ and
$V_\alpha=\bar\alpha^\perp/\langle\bar\alpha\rangle$,
respectively (see \eqref{eq:polar-space}).

\begin{lemma}\label{lem:binary}
The actions of $\Co_2$ on $V_\alpha$ and of $\Co_1$ on $V_2$ are
faithful and irreducible over $\mathbb F_2$.
\end{lemma}
\begin{proof}
Faithfulness on $V_\alpha$ was proved in
Section~\ref{sec:transitivity}. An element of order $23$ in
$\Co_2$ acts without nonzero fixed vectors on this
$22$-dimensional space.
Indeed, it acts semisimply and, by faithfulness, has a nontrivial
eigenvalue over the algebraic closure of $\mathbb F_2$. Since
$2$ has order $11$ modulo $23$, that eigenvalue and its inverse
belong to disjoint Frobenius orbits of length $11$. Both occur
because the form is nondegenerate and invariant. This accounts for
the full dimension.

If $V_\alpha$ were reducible, a proper nonzero submodule or its
orthogonal complement would have dimension at most $11$.
The element of order $23$ acts nontrivially there, so $\Co_2$
acts faithfully by simplicity. But $5^3\mid|\Co_2|$ by
\eqref{eq:order}, whereas $5^3\nmid|\GL_{11}(2)|$. Of the factors
$2^i-1$ for $1\le i\le11$, only $i=4,8$ contribute a factor of five,
each just once.

The simple group $\Co_1$ acts faithfully on $V_2$ since $\Co_2$
acts nontrivially. If $V_2$ were reducible, taking orthogonal
complements would give a submodule $W$ with $1\le\dim W\le12$.
Fix $0\ne w\in W$. Of three minimal vectors $\beta,\gamma,\beta-\gamma$
with $(\beta,\gamma)=2$, at least one, say $\alpha$, pairs evenly
with $w$. The image of $W\cap\bar\alpha^\perp$ in $V_\alpha$ is a
$\Co_2$-submodule of dimension at most $12$, hence zero. Thus
$w=\bar\alpha$ and $W$ contains all $98280$ minimal classes by
transitivity, contradicting $|W|\le2^{12}$.
\end{proof}

\newpage
\subsection{Application to the Monster and the Baby Monster}
Take the elementary pair $e=e_0$, $g=g_0$ of
\eqref{eq:marked-axis}. Since $te=e$, we have
$z_1=tz_0t^{-1}=\tau_e\tau_{tg}$. The labels of $e$ and $tg$
are $\alpha=\sqrt2(\varepsilon_i-\varepsilon_j)$ and
$\beta=\sqrt2(\varepsilon_i+\varepsilon_j)$, respectively.
Thus $z_1\in Q_e$ has image $\bar\alpha+\bar\beta$ in $V_2$.
Since $\bar\beta\notin\langle\bar\alpha\rangle$, the image in
$V_\alpha$ is also nonzero. Thus $z_1$ is noncentral in both
$Q$ and $Q_e$.

\begin{theorem}\label{thm:monster-simple}
The group $K$ is nonabelian simple.
\end{theorem}
\begin{proof}
Take $(X,L,E)=(K,H,Q)$ in Lemma~\ref{lem:local-simple}.
We have $C_K(z_0)=H$ by \eqref{eq:centralizer}, and
$H/Q\simeq\Co_1$ acts faithfully and irreducibly by
Lemma~\ref{lem:binary}. Every nontrivial normal subgroup therefore
contains $\langle H,t\rangle=K$ by Section~\ref{sec:cubic}.
Finally, $K$ is nonabelian because $Q$ is.
\end{proof}

Let $\pi\colon K_e\to\Baby_e$ be the quotient map. Since $z_0,t\in K_e$,
all $z_i$ lie in $K_e$, and we put $\bar z_i=\pi(z_i)$.

\begin{lemma}\label{lem:baby-centralizer}
The preimage of $C_{\mathbb B_e}(\bar z_0)$ in $K_e$ is $H_e$.
\end{lemma}
\begin{proof}
If $\pi(k)$ centralizes $\bar z_0$, then $kz_0k^{-1}$ equals $z_0$
or $z_0\tau_e$. Their traces differ, since $\Tr z_0=276$ and
$\Tr(z_0\tau_e)=\Tr\tau_{g}=4372$. Thus $k\in C_K(z_0)\cap K_e=H_e$.
The converse is immediate.
\end{proof}

\begin{theorem}\label{thm:baby-simple}
For every axis $e$, the group $\Baby_e$ is nonabelian simple.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:baby-order} we may keep $e=e_0$.
Apply Lemma~\ref{lem:local-simple} with
$(X,L,E)=(\Baby_e,\pi(H_e),\pi(Q_e))$, the involutions $\bar z_i$
and the element $\pi(t)$ of order three. By Lemma~\ref{lem:baby-centralizer},
$C_{\Baby_e}(\bar z_0)=\pi(H_e)$.
The group $\pi(Q_e)$ is extraspecial of order $2^{1+22}$ with
centre $\langle\bar z_0\rangle$. Indeed, quotienting $Q_e$ by
$\langle\tau_e\rangle$ preserves its commutator subgroup
$\langle z_0\rangle$ and leaves the nondegenerate commutator
pairing on $V_\alpha$. The image $\bar z_1$ is noncentral by the
calculation above, and $\pi(H_e)/\pi(Q_e)\simeq\Co_2$ satisfies
the module hypotheses by Lemma~\ref{lem:binary}.

Let $1\ne D\trianglelefteq\Baby_e$. Then $R=\pi^{-1}(D)$
contains $J_e=\langle H_e,t\rangle$, in particular
$\tau_{g}=z_0\tau_e$. As $R$ is normal in $K_e$ and $K_e$ is
transitive on the axes orthogonal to $e$, we have $\tau_f\in R$
for every $f\perp e$. By Lemma~\ref{lem:transitive} with $F=K$,
$R$ itself is transitive on these axes. It contains the stabilizer
$H_e$ of $g$ in $K_e$, so $R=K_e$ and $D=\Baby_e$.
Finally, $\Baby_e$ is nonabelian because $\pi(Q_e)$ is.
\end{proof}

\begin{corollary}[Transpositions]\label{rem:transpositions}
The axis involutions form a generating conjugacy class of
$\{3,4,5,6\}$-transpositions in $K$. The companion pairs at an
axis $e$ give a generating conjugacy class of
$13571955000$ $\{3,4\}$-transpositions in $\Baby_e$.
\end{corollary}
\begin{proof}
The first assertion follows from transitivity, equivariance,
Lemma~\ref{lem:dihedral} and simplicity of $K$.

For each $2A$ neighbour $f$ of $e$, we have $\tau_f\in K_e$
and $\pi(\tau_f)\ne1$. For distinct such neighbours $f,f'$, the
companion law and injectivity give $\pi(\tau_f)=\pi(\tau_{f'})$
exactly when $f'=\sigma_e f$. By
Corollary~\ref{cor:pair-orbit} with $F=K$, these $a/2$ involutions
form a single conjugacy class. For any two distinct images,
\eqref{eq:paired} lets us choose representatives whose product
has order $2$, $3$ or $4$, taking the $3A$ entry in row two.
Both orders three and four occur in the quotient since
$\ell_2,\ell_3>0$. An element of order three retains its order.
In row three the square of the product is conjugate to $z_0$,
so its trace is $276$ and it cannot equal $\tau_e$. The product
therefore retains order four in the quotient. By simplicity the
class generates $\Baby_e$.
\end{proof}

The size of this class is the permutation degree in the
$\{3,4\}$-transposition construction of Leon and Sims \cite{LeonSims}.

For a fixed companion pair, the four rows of \eqref{eq:paired}
partition the other pairs into sets of sizes
\[
 (\ell_1,\ell_2,\ell_3,\ell_4)
 =(3968055,2370830336,11174042880,23113728).
\]
These agree with the four nontrivial subdegrees of the Baby Monster
on its transpositions (\cite{vanBon}, Section~3.25).

\clearpage
\appendix
\section{Reduction by crosses}\label{app:crosses}

Let $\Phi$ be a $G$-invariant multilinear form as in
Lemma~\ref{lem:two}. We may assume that $\Phi$ has degree five.
Indeed, multiplying by copies of $h$ in new variables preserves
the hypotheses, since $h$ is nonzero on $\A$ and vanishes on $\X$.
We shall use triality to reduce the number of arguments outside $\A$.

\subsection{A matrix in one position}

We single out one argument, the \emph{mark}. By invariance it
suffices to take the mark in $\A$ if $M=\operatorname{span}(G\A)$
equals $\B$. By \eqref{eq:cycle}, $M$ contains $X_{ij}-X_{ij}^+$.
Projection onto the two $Q$-character spaces separates these vectors.
Since $H$ is transitive on minimal lines, $M$ contains $\X$.
Thus $M^\perp\subseteq\B^-$ is $G$-invariant. All three $z_i$
act on $M^\perp$ as $-I$, so $z_0z_1z_2=1$ forces $M^\perp=0$.

We shall express the mark as a linear combination of matrices
diagonal in suitable frames. For this we use the Golay description
of $\Lambda$ \cite{CS}. The extended binary
Golay code is doubly even and self-dual, with minimum weight eight.
Its words of weight eight, the \emph{octads}, form a Steiner system
$S(5,8,24)$, so any five positions lie in a unique octad.
The \emph{scaled coordinates} of $y\in\Lambda$ are the entries of
$\sqrt8\,y$. They are integers of the same parity. A tuple of
even integers occurs in this way precisely when the positions
with entry congruent to two modulo four form a Golay word and
the sum of the entries is divisible by eight.

Here the norm of a lattice vector means its squared length.
Each class in $\Lambda/2\Lambda$ containing a norm-eight vector
contains exactly $48$ such vectors. They form a \emph{cross},
and their $24$ mutually orthogonal lines form a \emph{frame}.
The group $\Co_0$ is transitive on crosses (\cite{CS}, Chapter~4).
In the coordinates of a cross its vectors are
$\pm2\sqrt2\,\varepsilon_i$. Choose $g\in H$ whose image in
$\Co_1$ takes the standard frame to this frame. For this cross
write $t$ for the conjugate by $g$ of the original triality.
It fixes the diagonal matrix units in the new frame.
The involutions $z_i=t^iz_0t^{-i}$ for $i=1,2$ belong to $Q$
and both map to the cross class in
$Q/\langle z_0\rangle$ (\cite{Seysen}, Section~5, Theorem~6.1
and its proof, and (8.1.1)--(8.1.2)).
Thus both fix $X_\beta$ precisely when $(y,\beta)$ is even
for a vector $y$ of the cross.

\subsection{Coordinate pairs and diagonal marks}

Call a minimal line a \emph{coordinate pair} in a cross if its
representatives are $\sqrt2(\pm\varepsilon_i\pm\varepsilon_j)$ in
the corresponding coordinates. If a minimal vector pairs evenly
with one vector of the cross, all its scaled coordinates are even.
It is then either a coordinate pair or of octad type, with eight
nonzero scaled coordinates $\pm2$. Thus a minimal line is a coordinate
pair precisely when a representative has inner product four with
some vector of the cross.

For a tetrad $I$ (a set of four positions) put
\[
 y(I,\epsilon)=\sqrt2\sum_{i\in I}\epsilon_i\varepsilon_i,
 \qquad \epsilon_i\in\{\pm1\}.
\]
These are Leech vectors of norm eight. We compare the \emph{same}
minimal line in two frames. If $g\in\Co_0$ maps a cross $C$ to
$C'$, the coordinates of $\beta$ in $C'$ are those of $g^{-1}\beta$
in $C$, up to a signed permutation.

\begin{lemma}\label{lem:tetrad}
Let $C$ be the original cross and $C'$ the cross containing
$y(I,\epsilon)$. A coordinate pair in $C$ supported in $I$ is
also a coordinate pair in $C'$. The same holds for a pair
supported in $J$ if $I\sqcup J$ is an octad.
\end{lemma}
\begin{proof}
Changing two signs leaves the class modulo $2\Lambda$ unchanged,
since half the difference has two scaled entries $\pm4$.
Also $y(J,\delta)$ lies in $C'$ whenever the two sign products
agree. Half the difference then has scaled entries $\pm2$ on
the octad, with an even number of minus signs. In either tetrad
we may thus match the signs on the two positions of the pair,
adjusting a third sign to preserve the product. This gives a
vector of $C'$ pairing to four with a representative of the line.
\end{proof}

\newpage
\begin{lemma}[Diagonal marks]\label{lem:cross-span}
Let three or four minimal vectors, with repetitions allowed, sum
to zero modulo $2\Lambda$. Consider the crosses in which all these
vectors have even scaled coordinates. For three vectors require
also that all three lines be coordinate pairs, and for four that
at least one be a coordinate pair. Then the matrices $yy^T$, as
$y$ runs through the vectors in these crosses, span $\A$.
\end{lemma}
\begin{proof}
\emph{Choosing coordinates.}
Given one or two coordinate pairs and a vector $\delta\in\Lambda$,
we can choose a frame in which $\delta$ has even scaled coordinates
and the given lines are still coordinate pairs. If the scaled
coordinates of $\delta$ are odd, take a tetrad $I$ containing
the supports of the pairs.
Changing one sign of $y(I,\epsilon)$ changes its pairing with
$\delta$ by an odd integer. Choose the signs to make this pairing
even and apply Lemma~\ref{lem:tetrad}.

Any two minimal vectors $\beta,\gamma$ with even inner product
can be made coordinate pairs simultaneously. For coincident lines
use transitivity on minimal lines. For orthogonal vectors use the
cross containing $\beta+\gamma$, which pairs to four with both.
Otherwise $|(\beta,\gamma)|=2$ by the Leech minimum.
Make $\beta$ a coordinate pair and the scaled coordinates of $\gamma$
even as above.
If $\gamma$ is of octad type, its octad contains both positions
of $\beta$ since each contributes at most one to the absolute
inner product. Take a tetrad in the octad through both positions,
with signs matching $\gamma$. The resulting tetrad vector has
inner product four with $\gamma$, and $\beta$ remains a coordinate
pair by Lemma~\ref{lem:tetrad}.

\emph{An initial frame.}
For three vectors the average squared length of a signed sum is
$12$. Every such sum belongs to $2\Lambda$, of minimum norm $16$,
so some signed sum vanishes. With these signs the three pairwise
inner products are $-2$. Make the first two vectors coordinate
pairs. Their supports meet in one position, where the entries
cancel, so the third is also a coordinate pair. Let $B$ be the
set of three positions involved.

For four vectors the inner products of any one with the other
three sum to an even integer. Choose two with even inner product
and make them coordinate pairs $\beta,\gamma$. Keeping both pairs,
make the scaled coordinates of the third vector $\delta$ even.
Those of the fourth are then even since the sum is zero modulo
$2\Lambda$. Let $B$ be the support of $\beta$.

\emph{Varying the frame.}
The initial frame supplies the diagonal matrix units up to scale.
Let $O$ be the support of $\delta$ in the four-vector case if it is
of octad type, and put $O=\varnothing$ otherwise. For $i\ne j$
we seek an octad split into tetrads $I,J$ such that
\[
 \{i,j\}\subset I,\qquad
 B\subset I\ \text{or}\ B\subset J,\qquad |I\cap O|\ \text{is even}.
\]
By Lemma~\ref{lem:tetrad}, for every $\epsilon$ the coordinate
pairs supported in $B$ are also coordinate pairs in the cross of
$y(I,\epsilon)$. In the four-vector case $y(I,\epsilon)$ pairs
evenly with $\beta,\gamma$ since their
scaled entries are multiples of four. The parity condition on
$|I\cap O|$ ensures an even pairing with $\delta$, and hence also
with the fourth vector.

Put $S=B\cup\{i,j\}$. If $|S|<4$, extend $S$ to a tetrad $I$
choosing the last position to give even intersection with $O$,
and take any octad through $I$. Otherwise choose an octad through
$S$. If $|S|=5$, then $O=\varnothing$ and we can take $I$ through
$i,j$ disjoint from $B$. If $|S|=4$, take $I=S$ unless $|S\cap O|$
is odd. In that event $B$ and $\{i,j\}$ are disjoint and the four
remaining positions of the octad meet $O$ in one or three points
by self-orthogonality. Thus we can adjoin two of them to $i,j$
with the required parity, leaving $B$ in $J$.

Writing $y_\epsilon=y(I,\epsilon)$, we obtain every off-diagonal
symmetric matrix unit from
\[
 E_{ij}=\frac1{32}\sum_{\epsilon\in\{\pm1\}^{I}}
             \epsilon_i\epsilon_j\,y_\epsilon y_\epsilon^T .\qedhere
\]
\end{proof}

\subsection{Eliminating the negative eigenspace}

Keep the mark in $\A$ and take the other arguments in $\A$,
on lines $\R X_\beta$, or in $\B^-$. We argue by induction on
the number $r$ of arguments in $\B^-$, leaving $r=0$ for the next
subsection. If $r$ is odd, invariance under $z_0$ forces the
value of $\Phi$ to vanish.

For $r=2$ or $4$ at most two minimal labels occur. Call them
$\beta,\gamma$, adding arbitrary minimal vectors if necessary.
Applying Lemma~\ref{lem:cross-span} to $\beta,\beta,\gamma,\gamma$,
we may take the mark to be $yy^T$ for a vector $y$ of a cross
pairing evenly with both labels. The triality of this cross fixes
the mark, and $z_1,z_2$ fix $\A$ and the chosen lines pointwise.

Split each argument in $\B^-$ into $z_1$-eigenvectors. On this
space $z_2=z_0z_1$ has the opposite signs. In each term one of
$z_1,z_2$ therefore acts by $-1$ on at most $r/2$ arguments.
A power of triality conjugates that involution to $z_0$ and fixes
the mark. We now have at most $r/2$ arguments in $\B^-$, and we
expand the others in $\B^+=\A\oplus\X$.

\subsection{The labels of the monomial arguments}
We are left with a matrix mark and all other arguments in $\B^+$.
Take each remaining argument in $\A$ or equal to some $X_\mu$.
The group $Q$ fixes $\A$ and acts on each $X_\mu$ by $\chi_\mu$.
Hence a term can be nonzero only if the labels of the arguments
in $\X$ sum to zero in $\Lambda/2\Lambda$. Distinct minimal lines
have distinct nonzero labels by the Leech minimum. Thus a single
argument in $\X$ gives zero, and two such arguments must have the
same label. Transitivity on minimal lines reduces that case to
the hypothesis of Lemma~\ref{lem:two}. The remaining cases have
three or four arguments in $\X$.

For the triality of the chosen cross, put
\[
 \mathcal C=\B^{\langle z_0,z_1\rangle}.
\]
This space is preserved by triality, which permutes the three
nonidentity elements of the four-group. It contains $\A$ and
exactly those lines $\R X_\mu$ whose labels pair evenly with the
cross class. The cycle \eqref{eq:cycle} holds in the coordinates
of this cross with corresponding choices of signs.
For a coordinate pair $\{\pm\mu\}$ we can therefore write $X_\mu$
as a sum of two vectors, one carried into $\A$ by $t$ and the other
by $t^{-1}$. We choose the cross so that the other arguments lie
in $\mathcal C$ and hence remain in $\B^+$ under either operation.

\paragraph{Three monomial arguments.}\label{app:triangle}
By Lemma~\ref{lem:cross-span} we may take the mark diagonal in
a cross in which all three lines are coordinate pairs.
Expand each of the three arguments into the two summands just
described. In each term either $t$ or $t^{-1}$ carries at least
two summands into $\A$. It fixes the mark and keeps all arguments
in $\mathcal C$. Thus at most two monomial arguments remain,
a case already settled.

\paragraph{Four monomial arguments.}\label{app:four}
Here Lemma~\ref{lem:cross-span} allows us to take a diagonal
mark with all four arguments in $\mathcal C$ and at least one
line a coordinate pair. Expand the argument on that line.
For each summand a power of triality takes it into $\A$, fixes
the mark and preserves $\mathcal C$. This leaves at most three
monomial arguments, completing the proof of Lemma~\ref{lem:two}.

\clearpage
\section{Invariant tensors for \texorpdfstring{$\Co_0$ and $\Co_2$}{Co0 and Co2}}\label{app:tensors}

We prove both parts of Lemma~\ref{lem:orth} by the same coordinate
argument. Let $\beta=2u$ be a minimal vector of $\Lambda$. We use
the action of $\Co_0$ on $V$ and of $\Co_2=(\Co_0)_\beta$ on
$W=u^\perp$. Each partition of the arguments into pairs defines
a \emph{pairing tensor}, the product of the inner products of the
paired arguments.

\begin{proposition}\label{pairing}
In the following two cases every invariant tensor is a linear
combination of pairing tensors.
\begin{enumerate}
\item On $V$, the tensor is $\Co_0$-invariant of even order at most
ten, and its slots can be partitioned into pairs such that the
tensor is symmetric within each pair.
\item On $W$, the tensor is $\Co_2$-invariant of order at most five
with no symmetry assumption, or of order six with the same symmetry
within pairs as above.
\end{enumerate}
In particular the odd-order tensors in the second case vanish.
\end{proposition}

To deduce Lemma~\ref{lem:orth}, polarize a homogeneous polynomial
of degree $d$ on $\A$ and substitute
$(vw^T+wv^T)/2$ in each matrix slot. These matrices span $\A$.
The resulting $2d$-linear form is symmetric within each pair of
vector slots. For $\Co_0$ and $d\le5$ the first assertion applies directly.
For $\Co_2$ and $d\le3$ split $V=\R u\oplus W$ and put $u$ into some slots,
taking the others in $W$. At most six slots remain, and if six
remain they still occur in symmetric pairs. The same argument
applies to any $\Co_2$-invariant bilinear form on $\A$.
Pairing tensors are orthogonally invariant, proving the lemma.
This also proves directly that the invariant quadratic forms on $W$
are multiples of the squared norm.

\begin{proof}[Proof of Proposition~\ref{pairing}]
We use the following standard coordinate facts \cite{CS,BC}.
The Golay sign changes and $M_{24}$ act on $\Lambda$.
The group $M_{24}$ is five-transitive, and the pointwise stabilizer
of an octad acts transitively on the sixteen outside positions.
A sextet is a partition into six tetrads such that the union of
any two is an octad. Every tetrad determines a sextet. Indeed,
the five octads through it partition the other twenty positions
into five tetrads by the Steiner property, and the symmetric
difference of any two of these octads is again an octad.
On the six tetrads there is a Leech isometry acting as
\[
 H_4=I_4-\tfrac12 J_4\quad\text{on one tetrad and}\quad
 -H_4\quad\text{on each other tetrad},
\]
where $J_4$ is the all-ones matrix (\cite{BC}, Section~6). In the
$W$ case take $u=(\varepsilon_1-\varepsilon_2)/\sqrt2$ and let
the distinguished tetrad $T_0$ contain $1,2$. The isometry fixes $u$.

For $W$ it suffices to match the tensor by a sum of pairing tensors
on $\varepsilon_3,\ldots,\varepsilon_{24}$. Indeed, complete these
vectors to a basis of $W$ by $w_0=(\varepsilon_1+\varepsilon_2)/\sqrt2$.
For any basis tuple containing $w_0$, choose two unused indices
$p,q\ge3$ and take $T_0=\{1,2,p,q\}$. The isometry sends $w_0$
to $-(\varepsilon_p+\varepsilon_q)/\sqrt2$ and all other entries
of the tuple into the span of $\varepsilon_3,\ldots,\varepsilon_{24}$.
Thus the restriction determines the invariant tensor.

\smallskip\noindent\emph{Odd support.}
For each component of the tensor in the coordinate basis, call the
set of indices occurring with odd multiplicity its \emph{odd support}.
On $V$ the Golay sign changes force the odd support of a nonzero
component to be a word of the dual code. Since the code is self-dual
and doubly even, only the empty set and octads are possible.
For an octad in order eight each index occurs once. In order ten
either one further index occurs twice outside the octad, or one
octad index occurs three times and the other seven once each.

For $W$ the sign changes corresponding to Golay words that vanish
at positions $1,2$ fix $u$ and $w_0$. The dual of the shortened
code on the last $22$ positions consists of the restrictions of
Golay words. Indeed,
before puncturing, the orthogonal complement is the sum of the
Golay code and $\langle\varepsilon_1,\varepsilon_2\rangle$ over
$\mathbb F_2$. Hence the odd support on the last $22$ positions
is either empty or a set of six indices completing $1,2$ to an
octad. In the latter case all six slots are occupied. In particular,
every invariant tensor of odd order in the stated range vanishes.

\newpage
\noindent\emph{The tetrad argument.}
Suppose a component with nonempty odd support remains. Let $O$
be the corresponding octad, adjoining $1,2$ in the $W$ case.
Among the prescribed pairs of slots choose one whose indices
$p,q$ each occur just once. Even in order ten this is possible,
since at least seven indices occur just once.

Take a tetrad $T=\{p,q,r,s\}$ with $r,s$ outside $O$ and absent
from the component. For $W$ we need $1,2$ in another tetrad $T_0$
of its sextet. Choose an octad $U$ through $1,2,p,q$ and a point
outside $O$. By the Steiner property $U\cap O=\{1,2,p,q\}$.
Take $r,s$ in $U\setminus O$ and $T_0=U\setminus T$.

In the chosen slots insert
\[
 D=\varepsilon_p^{\otimes2}+\varepsilon_q^{\otimes2}
       -\varepsilon_r^{\otimes2}-\varepsilon_s^{\otimes2},
\]
and let the other arguments range over the span of the coordinate
vectors outside $T$ for $V$, or outside $T\cup T_0$ for $W$.
This subspace contains all the remaining entries of our tuple.

We claim that this contraction vanishes. It suffices to take basis
vectors in the remaining slots. If all their multiplicities are
even, there are at most four distinct indices for $V$ and at most
two for $W$. Five-transitivity, fixing $1,2$ as well in the $W$
case, makes the four diagonal coefficients equal. If some
multiplicity is odd, the sign changes force all four coefficients
to vanish except possibly in order ten on $V$, when the eight
remaining indices form an octad disjoint from $T$. The pointwise
stabilizer of that octad again makes the four coefficients equal.
In either case the signs in $D$ cancel.

The sextet isometry preserves this subspace and sends $D$ to
\[
 -E_{pq}+E_{rs},\qquad
 E_{ij}=\varepsilon_i\otimes\varepsilon_j+
        \varepsilon_j\otimes\varepsilon_i .
\]
The contraction with this tensor also vanishes. Now restore
the original indices in the other slots. A nonzero $E_{rs}$ term
would require $O\mathbin{\triangle}T$ to be a Golay word. This
is impossible since $O$ is a word and $T$ has weight four.
By symmetry the $-E_{pq}$ term is minus twice the original
component, which must therefore vanish.

\smallskip\noindent\emph{Subtracting the pairing tensors.}
Every remaining component has even multiplicities. Let the order
be $2m$. When $m$ distinct indices each
occur twice, transitivity shows that the coefficient depends only
on the pairing of the slots. Here $m\le5$ on $V$, and on $W$ we
use $m\le3$ and the three-transitivity of the subgroup of $M_{24}$
fixing $1,2$ pointwise. Subtract the sum of the corresponding
pairing tensors with these coefficients. On such a tuple only
its own pairing takes value one. The remainder now vanishes on all
such tuples and still has zero components of nonempty odd support.

We proceed by descending induction on the number $j<m$ of
distinct indices. By transitivity we may place them in separate
tetrads, avoiding $T_0$ for $W$. Apply the sextet isometry. If
the occurrences of one index split among several indices, the
resulting term has more than $j$ distinct indices and vanishes
by induction. In every other term transitivity gives the original
coefficient. An index occurring $2a$ times contributes a factor
$4\cdot2^{-2a}$, since each matrix entry on its tetrad is $\pm1/2$.
The component is thus $4^{j-m}$ times itself, so it vanishes.

For $W$ the initial observation about $w_0$ completes the proof.
\end{proof}

\end{document}